\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={The largest prime factor of n² + 1 at almost every split prime},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ov}{\overline}

\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb T}
\newcommand{\n}{\mathfrak n}

\newcommand{\Q}{\mathbb Q}
\newcommand{\cS}{\mathcal S}
\newcommand{\cA}{\mathcal A}
\newcommand{\cR}{\mathcal R}

\newcommand{\cP}{\mathcal P}
\newcommand{\cI}{\mathcal I}
\newcommand{\cT}{\mathcal T}
\newcommand{\Bf}{\mathsf B}
\newcommand{\ra}{\mathfrak a}
\newcommand{\rb}{\mathfrak b}
\newcommand{\rd}{\mathfrak d}
\newcommand{\rr}{\mathfrak r}
\newcommand{\rp}{\mathfrak p}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\flr}[1]{\lfloor #1\rfloor}

\newcommand{\ang}{\operatorname{arg}}

\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother

\begin{document}
\begin{center}
{\LARGE\bfseries The largest prime factor of $n^2+1$\\[4pt]at almost every split prime\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $A>0$ and $0<\delta<1$ be fixed. For almost every prime
$p\equiv1\bmod4$, there are more than $p^A$ positive integers
$n$ in each of the two classes $n^2\equiv-1\bmod p$ for
which $p$ is the largest prime factor of $n^2+1$, every
other prime factor is at most $p^\delta$ and $\mu(n^2+1)=1$.
The same holds for sign $-1$. The exceptional primes can be
taken to have convergent reciprocal sum. More precisely,
one exceptional set works for all $A,\delta$ and contains
$O_\varepsilon(P/(\log P)^{2-\varepsilon})$ primes in
$(P,2P]$ for every $\varepsilon>0$.

For $P<p\le2P$ we count in $(X,2X]$ with $X=P^D$ for any
fixed $D>24$. We prescribe the number of prime divisors in
an intermediate range and obtain the same logarithmic exponent
for each sign as for the count with only this prescription and
the prescribed residue class. We may also prescribe a
squarefree product of several large split primes.
The proof uses exchanges between two factorizations.
An exchange may lose the prescribed prime. Distinct exchanges
give negatively correlated tests at that prime. A separate
rank argument bounds the number of factorizations counted
at any one retained integer.
\end{abstract}
\tableofcontents
\clearpage
\section{Prescribing the largest prime}\label{sec:question}

Let $P^+(m)$ denote the largest prime factor of $m>1$, with
$P^+(1)=1$. Consider the two counts
\[
 S(P)=\#\{n\ge1:P^+(n^2+1)\le P\},\qquad
 s(p)=\#\{n\ge1:P^+(n^2+1)=p\}.
\]
The first is finite for each $P$, by the theorem of St{\o}rmer \cite{Stormer}.
The second is its jump at $p$. All odd primes that occur are
split primes, meaning $p\equiv1\bmod4$. How often can one
guarantee a large jump?

This question arises from Gauss's table of factorizations.
See the transcription and the third part of Problem~10 in
\cite[pp.~21--22]{Questions}. For example the table has more
entries at 37 than at 41. The finiteness argument via a negative
Pell equation also gives a way to compute $S(P)$. Najman
\cite[Theorem~1(e)]{Najman} found 811 solutions with largest
prime factor below 200.

Write $\mu$ for the M\"obius function and
$\lambda(m)=(-1)^{\Omega(m)}$, where prime factors in $\Omega$
are counted with multiplicity. We give bounds separately on
the squarefree values of either parity.

\begin{thm}\label{th:jump}
There is a set $\mathcal E$ of primes with
$\sum_{p\in\mathcal E}1/p<\infty$ such that, for every
$A>0$ and $0<\delta<1$, all sufficiently large split primes
$p\notin\mathcal E$ satisfy, for each $\sigma\in\{1,-1\}$
and each root $z_0$ of $-1$ modulo $p$,
\[
 \#\{n\ge1:n\equiv z_0\bmod p,\ P^+((n^2+1)/p)\le p^\delta,
                    \ \mu(n^2+1)=\sigma\}>p^A .
\]
In fact we may take
$\#(\mathcal E\cap(P,2P])\ll_\eps P/(\log P)^{2-\eps}$
for every fixed $0<\eps<1$.
\end{thm}

For a quantitative form take $P\to\infty$ and fix
\begin{equation}\label{eq:size}
 D>24,\qquad 0<\alpha<1/D,\qquad X=P^D,\qquad L=\log X,
 \qquad \ell=\log L.
\end{equation}
We use $n\sim X$ to mean $X<n\le2X$ and similarly for $p\sim P$.
For $p\sim P$ split and $z_0^2\equiv-1\bmod p$, let
$N_\sigma(p,z_0)$ count $n\sim X$ with
\begin{equation}\label{eq:condition}
 n\equiv z_0\bmod p,\qquad P^+((n^2+1)/p)\le X^\alpha,\qquad
                          \mu(n^2+1)=\sigma .
\end{equation}
In particular the large prime occurs once.

\begin{thm}\label{th:numeric}
Apart from $O_{D,\alpha}(P/(\log P)^{1.006})$ split primes
$p\sim P$,
\[
                   \min_{\substack{\sigma=\pm1\\z_0^2\equiv-1\bmod p}} N_\sigma(p,z_0)
                             \ge \frac{X}{p L^{0.535}} .
\]
For each $0<\eps<1$ the same conclusion with $4.048$ in place
of $0.535$ holds apart from $O_{D,\alpha,\eps}(P/(\log P)^{2-\eps})$
split primes in the interval.
\end{thm}

To obtain Theorem~\ref{th:jump}, for each integer $j\ge3$
take $D=j+25$, $\alpha=1/(jD)$ and $\eps=1/j$ in the second
bound. Beyond some dyadic $T_j$ this gives more than $p^j$
solutions per root and sign with other prime factors at most
$p^{1/j}$, apart from at most $P/(\log P)^{2-2/j}$ exceptions
in each dyadic interval. The extra $1/j$ in the exponent
absorbs the implied constant. Take the $T_j$ strictly increasing.
On each dyadic interval starting at $T_j\le P<T_{j+1}$ put
only the exceptions for this $j$ into $\mathcal E$.
Now $j\to\infty$ with $P$ and all fixed $A,\delta$ are
covered. Two adjacent dyadic intervals cover any $(P,2P]$,
and summing the reciprocal bounds with $\eps=1/2$ proves
convergence. This leaves open a bound for
every individual prime, the size of possible drops between
successive split primes and the order of growth of $\log S(P)$.

\subsect{A count with the correct logarithmic exponent}
For the estimates above we can require that $n^2+1$ have
many prime divisors in a specified range. Let
\begin{equation}\label{eq:list}
 T=L/\ell^4,\qquad
 \cS=\{q\text{ split prime}:\ell^4<\log q\le T\},\qquad
 \Lambda=\sum_{q\in\cS}2/q=\ell-8\log\ell+o(1).
\end{equation}
Here and below we use the prime number theorem in fixed
progressions. Put $S_m=\{q\in\cS:q\mid m\}$ and
$\omega_*(m)=|S_m|$. For $w>0$ let
\[
 I(w)=1-w+w\log w,\qquad a_*(w)=w(1+\log(5/w))-3 .
\]

We can prescribe several large prime factors simultaneously.
Fix $D\alpha<\theta<1$ and let $\mathcal Q$ consist of
the squarefree integers $Q\sim P$ all of whose prime
factors are split and exceed $P^\theta$. Write
$\cR(Q)=\{z_0\bmod Q:z_0^2\equiv-1\bmod Q\}$. For
$z_0\in\cR(Q)$ let $N_\sigma(Q,z_0;s)$ count $n\sim X$
with
\[
 n\equiv z_0\bmod Q,\qquad P^+((n^2+1)/Q)\le X^\alpha,
 \qquad \mu(n^2+1)=\sigma,\qquad \omega_*(n^2+1)=i+b ,
\]
where $i,b$ are specified below. Thus the product of all
prime factors above $X^\alpha$ is exactly $Q$.

\begin{thm}\label{th:main}
Fix $11/5\le s\le5$ and $1<a<a_*(s)$. Put
\[
 u=4s/5,\quad v=s/5,\qquad
 b=\flr{u\Lambda},\qquad i=\flr{v\Lambda}.
\]
For every fixed $\xi>0$, apart from $O(P/L^a)$ members
$Q\in\mathcal Q$, simultaneously for every $z_0\in\cR(Q)$
and both signs,
\begin{equation}\label{eq:main}
 \frac XQ L^{-I(s)-\xi}\le N_\sigma(Q,z_0;s)\le
 \#\{n\sim X:n\equiv z_0\bmod Q,\ \omega_*(n^2+1)=i+b\}
 \le\frac XQ L^{-I(s)+\xi}.
\end{equation}
The last inequality holds for all $Q\in\mathcal Q$.
The constants may depend on $D,\alpha,\theta,s,a,\xi$.
\end{thm}

For $s=11/5$ one has $I(s)<0.53461$ and $a_*(s)>1.00615$,
and for $s=5$ one has $I(s)<4.0472$ and $a_*(s)=2$.
This proves Theorem~\ref{th:numeric} from Theorem~\ref{th:main}.
Here one may take $\theta=(1+D\alpha)/2$ for the prime
case. The restriction $D>24$ allows us to sum a matrix
counting error of size $X^{3/4+o(1)}$ over $O(P^6)$
classes in a second moment. The comparison in \eqref{eq:main} is on the scale of powers
of $\log X$. It does not assert equal frequencies of the signs.

\subsect{Earlier work}
Dartyge \cite{Dartyge} and Harman
\cite{Harman08,Harman} obtained lower bounds of positive
density up to $X$ for smoothness bounds of the form
$X^\alpha$, reaching $\alpha=0.567$ in \cite{Harman}.
Bober, Fretwell, Martin and Wooley
\cite[Corollary~1.2]{BFMW} obtained infinitely many values
for every $\alpha>0$ for any quadratic by composition.
For the positive M\"obius sign Del Gobbo
\cite[Theorem~1]{DG} gives an elementary construction
with $P^+(n^2+1)<n$. Our earlier preprint
\cite[Corollary~1.6]{Roots} gives at least $X/L^{0.088753}$
arguments for each M\"obius sign for every fixed positive
smoothness exponent. It follows already that $S(P)/P^A$
tends to infinity for every fixed $A$, by using
$X=P^{A+1}/2$ and the threshold $n^{1/(A+1)}$.
Such a lower bound need not detect a jump at most primes.
Even an error $o(1)$ in reciprocal prime mass could absorb
the entire interval $(P,2P]$.

We build on the exchange and angular arguments of \cite{Roots},
developed from \cite{Farey,Quad}. The intervals and factor counts
here require different parameter ranges. We give the arguments
needed below, including the estimates of the angular sums.
Our argument averages a sparse set of prescribed large
primes through the exchanges and recovers a logarithm in
passing from factorizations to individual arguments. The second
step concerns the concentration of logarithms of divisors,
as in questions on the Erd\H os--Hooley $\Delta$-function
and on divisors in intervals \cite{KTHooley,Ford,FQ}. Here we need a
bound uniform in the centre of the interval for a list with
counts prescribed on both sides of a factorization. The
choice of pivot columns in Section~\ref{sec:products} has
a direct precedent in the work of Ford, Green and
Koukoulopoulos \cite[\S\S4.1--4.2]{FGK}. For the relation
between equal sums in random sets and close divisors of
typical integers see also \cite[Theorem~2 and Lemma~5]{HZ}
and \cite[Theorem~1.2]{MaoSong}. In \cite{Ends} we studied
the passage from factorizations to arguments for a different
selection, without the imposed large prime. Here we only
need the multiplicity to logarithmic precision.

\section{How the prescribed prime can move}\label{sec:exchange}

Consider the two factorizations
\[
 22^2+1=97\cdot5,\qquad
 216^2+1=97\cdot13\cdot37,\qquad 216=22+2\cdot97 .
\]
Interchanging 5 and 13 between the quotients leads to
\[
 18^2+1=25\cdot13,\qquad
 68^2+1=25\cdot5\cdot37,\qquad 68=18+2\cdot25 .
\]
The product of the quotients and their two Liouville signs
are unchanged. The common divisor has lost the prime 97.

\subsect{The space of exchanges}
Identify $\Z^2$ with $\Z[\mathrm i]$ and let $Nx=x\cdot x$.
A primitive vector has coprime coordinates. Count pairs of
vectors up to simultaneous rotation by a multiple of $\pi/2$.
Each incidence
\[
                     n^2+1=rd,\qquad n,r,d>0
\]
gives exactly one such pair $x,z$ with
\begin{equation}\label{eq:basis}
                 Nx=d,\qquad Nz=r,\qquad x\cdot z=n,
                           \qquad \det(x,z)=1 .
\end{equation}
Indeed the integral form with Gram matrix
$\left(\begin{smallmatrix}d&n\\n&r\end{smallmatrix}\right)$
is properly equivalent to the sum of two squares. On a
shortest nonzero vector, completed to an oriented basis,
the first diagonal entry $d_0$ is at most the second.
Reduce the off-diagonal entry to modulus at most $d_0/2$.
Then $1\ge3d_0^2/4$, so $d_0=1$ and the reduced matrix is
the identity. Its integral rotations are precisely the four
units.

For $k>0$ the two quotients at $n,n+kr$ are the norms of
$x,x+kz$. We will also use other pairs of primitive vectors
$x,w$ of determinant $k$. Write
\[
            d=Nx,\qquad e=Nw,\qquad m=x\cdot w,\qquad
                          w\equiv c x\bmod k .
\]
The residue $c\bmod k$ is unique and a unit, as one sees in
a basis starting with $x$. In the initial pair $c=1$ and
$m=d+kn$. In the example $k=2$ and $m=49$ throughout.

\begin{lem}\label{lem:orbits}
For fixed positive $k$, the orbits of such pairs with $m>0$
are in bijection with $d,e,m>0$ and $c\in(\Z/k\Z)^\times$
satisfying
\begin{equation}\label{eq:orbit}
       de=m^2+k^2,\qquad
       k\mid m-cd,\qquad k^2\mid e-2cm+c^2d .
\end{equation}
If $t$ is a positive rational unit at the primes of $k$,
and $td,e/t$ are integers, then
\begin{equation}\label{eq:move}
             (d,e,m,c)\longmapsto(td,e/t,m,c/t\bmod k)
\end{equation}
preserves these conditions.
\end{lem}
\begin{proof}
Use the Gram matrix on the basis $x,(w-cx)/k$, taking any
lift of $c$. Its other two entries are the quotients in
\eqref{eq:orbit}. Conversely this matrix is integral positive
definite of determinant one, so the reduction just given
produces the basis, uniquely up to rotation. Reversing the
change of basis gives $w$ primitive since $(c,k)=1$.
Changing the lift only shears the basis. For \eqref{eq:move}
take a lift congruent to $c/t$ modulo $k^2$. The first
divisibility is preserved and the second numerator is
multiplied by $1/t$ modulo $k^2$.
\end{proof}

For $c=1$ we recover
\begin{equation}\label{eq:recover}
            n=(m-d)/k,\qquad r=(d+e-2m)/k^2 .
\end{equation}
In particular if $t\equiv1\bmod k$ an exchange gives
\begin{equation}\label{eq:moveR}
           r'=\frac{td+e/t-2m}{k^2}
                   = t^{-1}N\left(z-\frac{t-1}{k}x\right).
\end{equation}
These equations explain the two progressions in the example.
The new direction inside the norm is the object to test for
the large prime. The example alone gives no distribution for
that test.

\subsect{The weights}
Suppose a modulus $Q$ has a root for which a lower bound
fails. Select one such root per failing modulus. It suffices
to work with compatible selections. Indeed choose independently
one of the two roots $\zeta_p$ at each possible prime, with
equal probabilities. Each selected root agrees with all the
choices at its primes with probability $2^{-\omega(Q)}$,
where $\omega(Q)$ counts distinct prime factors. This
probability is bounded below in terms of $\theta$, since
$\omega(Q)\le2/\theta$ for large $P$. Thus some choice
retains a fixed positive proportion of the moduli. Denote by
$\zeta_Q$ the root specified by these choices.

We work uniformly on any $\cA\subseteq\mathcal Q$ with
$|\cA|\gg_\theta P/L^a$ and any such compatible labels.
Put
\begin{align}
  w_Q&=\prod_{p\mid Q}\frac1{p+1},\qquad
                  h=\sum_{Q\in\cA}w_Q\gg_\theta L^{-a},
                                                     \label{eq:mask}\\
 A(r,n)&=\frac1h\sum_{Q\in\cA}
                    \ind_{Q\mid r}\ind_{n\equiv\zeta_Q\bmod Q}.
                                                     \nonumber
\end{align}
The local factor is the probability that a random nonzero
vector modulo $p$ lies on one specified line. For $r\le X^3$,
$A(r,n)\ll_{D,\theta} L^a$, since $r$ has boundedly many
factors above $P^\theta$. Also $h\ll1$ by the harmonic sum.

Let $\pi_j$ be the probability of $j$ successes in independent
trials indexed by $q\in\cS$ with probabilities $2/q$. Write
\[
 \Bf_j(f)=\frac{\ind_{\omega_*(f)=j}}{\pi_j},\qquad
 H(r,n)=A(r,n)\Bf_i(r).
\]
Replacing the trials by independent Poisson variables of
the same means costs $O(\sum_{q\in\cS}q^{-2})\ll\exp(-\ell^4)$
in total variation, by comparing at each prime. For
$j=w\Lambda+O(1)$ and fixed $w>0$ this gives
\begin{equation}\label{eq:pi}
 \pi_j=(1+o(1))e^{-\Lambda}\frac{\Lambda^j}{j!}
       =L^{-I(w)+o(1)},\qquad \pi_{j-1}/\pi_j=w+o(1).
\end{equation}
After conditioning on such counts the error still saves
every power of $L$. In the Poisson model the positions,
given the count, are independent with law $2/(q\Lambda)$.
We refer to these as harmonic draws.

\subsect{The available length}
We choose $r$ a little smaller than $X$ to have many terms
of a progression in $(X,2X]$. Fix $\beta$ such that
\begin{equation}\label{eq:margin}
 I(u)<\beta<2u\log 2-1-I(v)-a,\qquad
 K=L^\beta,\quad Y_0=X/K,\quad Y=XK.
\end{equation}
For $u+v=s$, the difference $2u\log2-1-I(u)-I(v)$
is maximized at $u=4v$ and there equals $a_*(s)$.
The range is therefore nonempty. The lower inequality
gives $K\pi_b\to\infty$ and will suppress the diagonal
when the progression is squared. In each remaining pair
the $2b$ primes can be shared in $\binom{2b}{b}$ ways.
Preserving a size interval and a residue at $k\ll K$
uses $O(LK)$ cells. The upper inequality leaves room for
the variance cost $1/(h\pi_i)$ of the rare condition on $r$.

Sections~\ref{sec:lists} and \ref{sec:means} give the positive
counts and the means that enter the calculation.
Section~\ref{sec:argument} states the cancellation estimate
and deduces the theorem using the rank argument of
Section~\ref{sec:products}. Sections~\ref{sec:marks}
and \ref{sec:residues} carry out two different averages over
exchanges. The rest of the proof concerns angles of Gaussian
integers.

\section{Counting matrices with prime divisors specified}\label{sec:lists}

We need to observe both the lists of prime divisors in $\cS$
and the presence of moduli in $\cA$ with a specified root. We give the counting
argument of \cite[\S\S3--5]{Roots} here since a uniform
bound per residue class must be
summed even over pairs of large primes. We use $O_B(L^{-B})$
for an error available for every fixed $B>0$ when so stated.

\subsect{A box estimate}
Write
\[
  g=\begin{pmatrix}a_0&u_0\\ c_0&b_0\end{pmatrix},\qquad
              J(q)=q^3\prod_{p\mid q}(1-p^{-2}).
\]
We use the following form of \cite[Lemma~2.1]{Quad}.

\begin{lem}\label{lem:box}
Suppose $\det g=k\ge1$, the first column is primitive and
$a_0,u_0,c_0$ lie in intervals with $a_0\asymp\sqrt V$,
$|u_0|,|c_0|\ll\sqrt V$. For $q\le V$ prescribe a class of
determinant $k$ modulo $q$ with $(a_0,c_0,q)=1$.
There are $J(q)$ such classes. The count in any one is
\begin{equation}\label{eq:box}
  \frac1{\zeta(2)J(q)}
   \iiint\frac{\dd a_0\dd u_0\dd c_0}{a_0}
                +O_\eta\big(\sqrt k\,V^{3/4+\eta}\big)
                      \qquad(\eta>0),
\end{equation}
where the integral is over the three intervals.
\end{lem}
\begin{proof}
There are $q^2\prod_{p\mid q}(1-p^{-2})$ first columns and
$q$ choices of second column, a translate of the multiples of
the first. Write $a_*,u_*,c_*,b_*$ for representatives.
For each $a_0\equiv a_*\bmod q$, put
$u_0=u_*+qi_0$, $c_0=c_*+qj_0$. The congruence is
\[
 qi_0j_0+c_* i_0+u_* j_0+(k+u_*c_*-a_0b_*)/q
                                    \equiv0\bmod a_0 ,
 \qquad (a_0,c_0)=1.
\]
Write $a_0=a_1a_2$, with $a_1$ supported on primes of $q$
and $(a_2,q)=1$. Modulo $a_1$, $c_0$ is a unit and $j_0$
determines $i_0$. Modulo $a_2$ we have $c_0$ running over
units and $u_0=-k/c_0$. Thus the complete sum at frequencies
$(j,l)$ on $(i_0,j_0)$ modulo $a_0$ is bounded by
\[
   a_1\tau(a_2)\sqrt{k a_2(j,l,a_2)}
\]
by the Weil bound for Kloosterman sums, for example
\cite[Lemma~10.4]{Maynard}. Here $\tau$ counts divisors.
Expand the two interval indicators with multiplicity modulo
$a_0$. The normalized coefficients are $O(1)$ at zero and
$O(1/|j|)$ at nonzero centred frequencies $j$. For
$(j,l)\ne(0,0)$ bound $\sqrt{(j,l,a_2)}$ by the sum of
$\sqrt f$ over divisors of this gcd. A nonzero harmonic sum
over multiples of $f$ costs $O(\log(2V)/f)$. Thus the error
per $a_0$ is $\ll_\eta\sqrt{k a_0a_1}\, V^\eta$.
Sum using
\[
 \sum_{a_0\ll\sqrt V}\sqrt{a_1}\ll\sqrt V
     \prod_{p\mid q}(1-p^{-1/2})^{-1}\ll_\eta V^{1/2+\eta}
\]
and start with smaller $\eta$.

The zero frequency uses $a_1\varphi(a_2)$ solutions.
Writing $I_u,I_c$ for the intervals, its contribution is
\[
 \frac{|I_u||I_c|}{q^2 a_0}
             \sum_{\substack{f\mid a_0\\(f,q)=1}}\frac{\mu(f)}f
            +O(1).
\]
For $(f,q)=1$ the sum of $1/a_0$ in its interval with
$f\mid a_0$ and $a_0\equiv a_*\bmod q$ equals
$(fq)^{-1}\int\dd t/t+O(V^{-1/2})$ there. Sum over
$f\ll\sqrt V$ and extend the main series to infinity at
total error $O(\sqrt V\log(2V))$. This gives \eqref{eq:box}.
\end{proof}

\subsect{Two scales}
In \eqref{eq:orbit}, for $d,e\asymp Y$ and
$1\le k\le L^{O(1)}$, we can use a bounded number of boxes
as in Lemma~\ref{lem:box} with $V=Y$, rotating to put a large
positive coordinate at the pivot $a_0$. Their total volume,
including $1/\zeta(2)$, is $O(Y)$. For upper bounds we may
ignore primitivity of the second vector. For any $k_1\mid k$
the multiple of the first column giving the second modulo
$k_1$ is uniform over all $k_1$ residues in these box main
terms.

For \eqref{eq:basis} impose intervals on $n/X,r/Y_0$ in
a fixed compact subinterval of $(0,\infty)$. We allow
bounded smooth functions of these variables and
$(n+kr)/X$ with derivatives bounded by a fixed power of
$L$, $|k|\ll K$. Count orbits, thus dividing by four for
rotation-invariant tests. The main term without congruences
is a common volume of order at most $X$, gaining a factor
$O(\delta)$ if the interval for either coordinate has
length $\delta$. To see this, take the columns $x,z$ in
$g$, use disjoint choices of pivot by rotations and set
\[
      \theta=x/\sqrt Y,\qquad l=K u_0/a_0 .
\]
Then $z/\sqrt{Y_0}=l\theta+O(X^{-1})$. The limiting
coordinates $lN\theta,l^2N\theta$ of $n/X,r/Y_0$ have
nonvanishing Jacobian in $(N\theta,l)$ on these compact
ranges, and the density in \eqref{eq:box} is proportional
to $X\dd\theta_1\dd\theta_2\dd l$. In a class the volume
is divided by $J(q)$. A grid of side $X^{-\kappa}$ in
$a_0/\sqrt Y,c_0/\sqrt Y,u_0/\sqrt{Y_0}$ gives error
\begin{equation}\label{eq:grid}
 O\left(\frac{X^{1-\kappa}L^{O(1)}}{J(q)}
                    +X^{3/4+3\kappa+\eta}\right)
\end{equation}
per class, for any small fixed $\eta,\kappa>0$. Indeed
boundary boxes have normalized volume $O(X^{-\kappa})$ by
the Jacobian and the straight pivot boundaries. Use a
smaller exponent in \eqref{eq:box} to absorb powers of $L$.

\subsect{Congruences depending on earlier observations}
The following rule will be used for bounded lists of tests
at each prime. In particular it allows the direction in
\eqref{eq:moveR} to depend on a list already observed.

\begin{lem}\label{lem:lists}
In the basis count just described use independent uniform
matrices of determinant one at each prime power, consistent
under reduction. One may read fixed congruences and make the
following observations away from their primes.
\begin{enumerate}
\item At primes $q\le e^T$, use events of probability $O(1/q)$
depending on the class modulo $q^j$ with $j$ bounded.
Observe the active primes where the event occurs, with the
entire local classes there if desired. After seeing this list
one may perform a second such observation on the inactive
primes, using the same matrices. The new rules are fixed by
the first list and must have probability $O(1/q)$ on fresh
uniform classes.
\item One may also require the image of a direction at
each $p\mid Q$, $Q\in\cA$, to belong to a prescribed line,
and sum over $Q$. One may combine two such tests, summed
over $Q,Q'\in\cA$, including $Q=Q'$. A direction means a vector of coefficients of a linear
combination of $x,z$, nonzero modulo the prime being used.
Both the directions and the lines may depend on the first list, provided in that case we give
zero weight when its length exceeds $\flr{\ell^2}$.
One may instead combine a single test with a square divisor
test $l^2\mid Nx\, Nz$ at a prime $e^T<l\le X^\gamma$,
summed over $l$, where $\gamma>0$ is sufficiently small
in terms of $D$ and $\gamma<\theta/D$.
\end{enumerate}
For tests on classes of matrices the count is taken
before division by four, with the corresponding volume.
Our applications on orbits use rotation-invariant tests.
For a function of the observations bounded by $L^{O(1)}$,
the sum equals the volume times the corresponding expectation
up to $O_B(XL^{-B})$ for every fixed $B$. In part 2 the
function is counted only on success of all the indicated
tests. The same assertion for part 1 holds in individual
boxes of determinant $1\le k\le L^{O(1)}$ and scale
$X^{4/5}\le V\le X^{6/5}$, with error $O_B(VL^{-B})$ and
the local classes of Lemma~\ref{lem:box}. There we may
also observe the multiple modulo a divisor of $k$ when
the other observed primes are coprime to $k$.
\end{lem}
\begin{proof}
Put $H_0=\flr{\ell^2}$. Specifying $O(H_0)$ primes in the
first part, their classes and the terms of an
inclusion-exclusion up to this order costs in total
$\exp(O(H_0T+H_0\log H_0))=X^{o(1)}$ choices and moduli
of size $X^{o(1)}$. This includes the modulus from $k$.
A nonzero direction at $p$ has a uniform nonzero image.
There are $p-1$ nonzero vectors on the specified line,
hence $O(p^2)$ successful matrix classes. For two tests
the number of classes is $O_\theta([Q,Q']^2)$, where
$[Q,Q']$ denotes the least common multiple. The two
tests at a common prime impose at least one line condition.
Thus the total is $O_\theta(P^6)$ including the sums over
the two moduli. For the
square test a bound by all classes costs $O(P^3 X^{7\gamma})$
including the marked prime. Choose $\gamma,\kappa,\eta$ so
\[
  3\kappa+\eta+\max(6/D,3/D+7\gamma)<1/4 .
\]
Thus all absolute matrix errors are admissible.

For the volume errors and the sieve remainders we give the
probability calculation. Conditional on each specified list,
the summed probabilities in part 2 are $O_\theta(1)$.
A single test has probability $w_Q$ and a pair has
probability at most $w_{[Q,Q']}$, extending the product
in \eqref{eq:mask} to the least common multiple. We have
\begin{equation}\label{eq:lcm}
 \sum_{Q,Q'\in\cA} w_{[Q,Q']}
  \le\sum_{Q\in\cA}w_Q\sum_{d\mid Q}\sum_{l\sim P/d}\frac1l
  \ll_\theta h
\end{equation}
by taking $d=(Q,Q')$ and $l=Q'/d$. The square test in
combination with one modulus costs $O(w_Q/l^2)$.
Indeed the two linearly independent
columns modulo $l$ hit the two isotropic lines simultaneously
with probability $O(l^{-2})$, and a simple hit lifts to a
zero of the norm modulo $l^2$ with probability $1/l$ by
adding $l$ times a multiple of the other column.
Primes in a fixed modulus can be included by a constant factor.

The expected number of sets of $H_0$ active primes is at most
$(C\ell)^{H_0}/H_0!$ for a fixed $C$, by Mertens' estimate.
We discard longer first lists at this cost, using the same
positive count on the actual matrices. For this step the extra tests either have fixed directions,
so that their summed probability is bounded as above, or
are not required because the weight is zero. When discarding
long second lists the first list is specified, so again the
directions are already known.
For lists of length at most $H_0$ specify first all their
members and classes. On the second list require initial
inactivity, and on the remaining primes impose absence of
the union of the two kinds of events by inclusion-exclusion
up to order $H_0-1$. The error is bounded by the sum at
order $H_0$ on both models. Excessive second lists can be
bounded by prescribing just $H_0$ of their members. The total
proportion for these remainders, apart from powers of $L$, is
at most
\[
 \left(\sum_{j\le H_0}\frac{(C\ell)^j}{j!}\right)^2
                  \frac{(C\ell)^{H_0}}{H_0!}\ll_B L^{-B}.
\]
The two sums before the last factor also bound the total
absolute proportions of the prescribed lists, and the
inclusion-exclusion itself costs at most another such sum.
These are powers of $L$, so \eqref{eq:grid} with its
denominator gives the required precision. The argument
permits averaging over auxiliary random choices by fixing
them first.
\end{proof}
\subsect{Using the rule}
At a split prime $q$ not dividing the determinant, the
images of two distinct projective directions are uniform
on ordered distinct points. This follows by rescaling two
representatives to prescribe their determinant. There are
two zero lines for the norm. The probabilities of a hit
and of two hits are therefore
\begin{equation}\label{eq:local}
              \frac2{q+1},\qquad \frac2{q(q+1)} .
\end{equation}
For a bounded number of distinct directions the full law of
the indicators differs from independent trials with parameter
$2/q$ by $O(q^{-2})$ in total variation, by first bounding
all multiple hits. A square in a given norm has probability
$O(q^{-2})$ by lifting. In particular for $1\le k\ll K$
the three directions $x,z,x+kz$ in \eqref{eq:basis}
have independent lists on $\cS$ up to $O_B(L^{-B})$ for
every $B$, and we may exclude repeated or common prime
factors there at that cost. All the weights $\Bf_i,\Bf_b$
are bounded by powers of $L$, also with bounded shifts of
their indices and the original normalizations.

Use the same notation $\cR(r)$ for roots at any modulus
$r$, and put $R(r)=|\cR(r)|$. In \eqref{eq:basis}, if
$p\mid r$ then $z$ is on one of the two lines modulo $p$.
More precisely, for $\zeta_p^2=-1$ one has
\begin{equation}\label{eq:line}
 p\mid r,\quad n\equiv\zeta_p\bmod p
       \quad\Longleftrightarrow\quad
 z\bmod p\in\langle(\zeta_p,1)\rangle .
\end{equation}
Indeed on this line $x\cdot z=\zeta_p\det(x,z)=\zeta_p$,
and the two lines give the two different roots. Thus
\eqref{eq:mask} is tested on specified lines. In fixed compact positive ranges for
$n/X,r/Y_0$ it follows that, with $d=(n^2+1)/r$ and
$e=((n+kr)^2+1)/r$,
\begin{align}
 \sum_{r,n:\,r\mid n^2+1} H(r,n)\Bf_b(d)\Bf_b(e)&\ll X ,
                                                   \label{eq:three}\\
 \sum_{r\sim Y_0}\sum_{z_0\in\cR(r)} H(r,z_0)&\ll X/K .               \label{eq:mass}
\end{align}
The first bound permits replacing individual normalized
weights by one, and gains $O(\delta)$ on a fixed relative
boundary strip of width $\delta$ in $r$ or $n$, up to
$O_B(X L^{-B})$. For the second, count $n$ on an enlarged
interval giving $\gg K$ terms per root. In a box of determinant
$1\le k\le L^{O(1)}$ and $Nx,Nw\asymp V$ the analogous total
for $\Bf_b(Nx)\Bf_b(Nw)$ is $O(V)$, or $O(V/k_1)$ if the
multiple modulo $k_1\mid k$ is specified.

The same list argument for $n$ alone proves, uniformly for
each $Q\in\mathcal Q$ and $z_0\in\cR(Q)$,
\begin{equation}\label{eq:upper}
 \#\{n\sim X:n\equiv z_0\bmod Q,\ \omega_*(n^2+1)=i+b\}
                      =(1+o(1))\frac XQ\,\pi_{i+b}.
\end{equation}
Indeed the probabilities at $q\in\cS$ are exactly $2/q$,
with counting error $O(1)$ per specified class in the
truncated sieve. The total $X^{o(1)}$ counting error is
negligible. This proves the upper bound in
Theorem~\ref{th:main}.

\begin{lem}\label{lem:squares}
For fixed $R_0\ge2$,
\[
 \sum_{\substack{r\sim Y_0,\ n\sim X,\ r\mid n^2+1\\
           l^2\mid n^2+1\ \text{for some prime }l>R_0}}
                 H(r,n)\Bf_b(d)\ll X/R_0+o(X),
\]
with implied constant independent of $R_0$.
\end{lem}
\begin{proof}
Up to $X^\gamma$ use Lemma~\ref{lem:lists}. For a split
prime outside $\cS$, the square divides $Nx\,Nz$ with
probability $O(l^{-2})$ independently of the lists and
the mark. Below $\cS$ this is an extra event of the first
observation, summed using the indicator of at least one
square. Within $\cS$ read the active lifts. Given the
local test at $l$, omit that prime from the other trials.
The two counts may each shift by one. The remaining
probabilities are $O(\pi_i\pi_b)$ by \eqref{eq:pi} and
\eqref{eq:local}, since $l>\exp(\ell^4)$. Thus the
normalized cost is $O(l^{-2})$ in the independent
calculation. This proves the first term.

For $X^\gamma<l\le X^{2/3}$ sum $O(X/l^2+1)$ over $l$.
If $l>X^{2/3}$ write $n^2+1=f l^2$ with $f\ll X^{2/3}$.
For fixed $f$ there are $O(\log X)$ solutions. Indeed
$f$ cannot be a square, and $n+l\sqrt f$ is a positive
unit of norm $-1$ of size $O(X)$ in a real quadratic
field. The ratio of distinct such units in increasing order
is uniformly bounded away from one by its integral trace.
This is the elementary bound used in \cite[Lemma~4.1]{Quad}.
There are $X^{o(1)}$ choices of $r$ per $n$ by the divisor
bound, so these two ranges cost $o(X)$ even with the weights.
\end{proof}

\section{The means for the two factors}\label{sec:means}

Write $F(f)=\ind_{P^+(f)\le X^\alpha}$ and
$g_m(f)=\ind_{(f,m)=1}$ for fixed $m\ge1$. In $\Z[\mathrm i]$
there are $R(f)$ primitive ideals of norm $f$, where an
integral ideal is primitive if it has no rational prime
divisor $(q)$. Indeed at a split prime one may take any
positive power of either of the two ideals but not both.
At 2 only exponent one is allowed and inert primes cannot
occur. These are precisely the local counts of roots of
$-1$. Put
\begin{equation}\label{eq:c}
 C_m=\frac{\pi}{4\zeta(2)}
     \prod_{q\mid m}\left(\sum_{j\ge0}\frac{R(q^j)}{q^j}\right)^{-1},
\end{equation}
where products indexed by $q$ here are over primes.
Let $\rho$ denote the Dickman function, one on $[0,1]$
and defined continuously by $t\rho'(t)=-\rho(t-1)$ for
$t>1$. It is positive at all finite arguments, by
$t\rho(t)=\int_{t-1}^t\rho(y)\dd y$ for $t\ge1$.

\begin{lem}\label{lem:means}
Let $\log Z/L\to t>0$, let $j=w\Lambda+O(1)$ for fixed
$w>0$ and fix $1\le c_1\le 2$. For $e_0=0$ or 1,
\begin{equation}\label{eq:principal}
 \frac1Z\sum_{Z<f\le c_1Z}
     R(f)g_m(f)\Bf_j(f)\lambda(f)^{e_0} F(f)
 \ \longrightarrow\
       \ind_{e_0=0}(c_1-1)C_m\rho(t/\alpha).
\end{equation}
With $F$ omitted replace the Dickman factor by one.
Both assertions also hold with $\Bf_j$ omitted.
\end{lem}
\begin{proof}
First omit $F$. For $\chi$ the nonprincipal character
modulo 4 the Dirichlet series of $R$ and $\lambda R$ are
respectively
\[
      \frac{\zeta(z)L(z,\chi)}{\zeta(2z)},\qquad
      \frac{L(2z,\chi^2)}{\zeta(z)L(z,\chi)}
                                    \quad(\Re z>1).
\]
Here $\chi^2$ is principal modulo 4. In the signed series
the numerator supplies $(1-q^{-2z})^{-1}$ at every odd
prime, cancelling the denominator's reciprocal factor at
inert primes and giving $(1-q^{-z})/(1+q^{-z})$ at split
primes. At 2 the signed factor is $1-2^{-z}$.
Thus on summing up to $U$ the means with $g_m$ are
$\ind_{e_0=0}C_m U+O_{m,B}(U/\log^B(2U))$ for each fixed
$B>0$. For the unsigned case count lattice points in a disk,
divide by four and remove the content by M\"obius inversion,
with error $O(\sqrt U\log(2U))$ before $g_m$. In the signed
case use the classical prime number theorem estimates
$\sum_{n\le U}\mu(n)\chi_0(n)\ll_B U/\log^B(2U)$
for $\chi_0=1,\chi$, and the hyperbola method on the two
reciprocal factors. The sums of the short coefficients
with reciprocal weight cost at most $\log(2U)$ each.
The factor supported on squares has absolutely convergent
series at $3/4$, as do the corrections removing the
finitely many Euler factors at $m$. Splitting their
convolution at $\sqrt U$ proves the assertion.

To require $q\mid f$ for a split prime $q\nmid m$, multiply
the series by
\[
            \frac{2(-1)^{e_0} q^{-z}}{1+(-1)^{e_0}q^{-z}} .
\]
For a set of $\le 3\ell^2$ primes from $\cS$ use the product
of these corrections. The sum of the absolute coefficients
with reciprocal weight is the product of $2/(q-1)$. At
$3/4$ the analogous product is $X^{o(1)}$, hence terms of
index $>U^{1/2}$ are harmless when $U\ge X^{\eta}$ for fixed
$\eta>0$. For the rest the errors above save arbitrary
powers of $L$, times the product of $2/(q-1)$. Specify
the $j$ primes and use inclusion-exclusion for the absence
of the rest up to order $\flr{\ell^2}-1$. The sum of these
absolute products over the choices is $L^{O(1)}$, and
the order-$\flr{\ell^2}$ remainder is negligible by the
unsigned bound as in Lemma~\ref{lem:lists}. The unsigned
main term now uses probabilities $2/(q+1)$, giving
$(1+o(1))\pi_j$ for the count. The signed main term is
zero. This proves the claims without $F$.

To insert $F$ exclude primes larger than $X^\alpha$ by
inclusion-exclusion. Only a bounded number of distinct
primes can occur. For an ordered tuple of $l$ distinct
split primes of product $d$, all above $X^\alpha$,
divide $f$ by $d$ and use the preceding mean, with
additional factor $(-1)^{l e_0}2^l$. The error from
common primes of $d$ and $f/d$ is negligible after
summation. Indeed $\sum_{n\le U}R(n)\ll U$ and
$R(ab)\le R(a)R(b)$, so repeated large primes cost
$\ll Z L^{O(1)}\sum_{q>X^\alpha}q^{-2}$ even before
cancellation. Each factorization of $f$ is counted
boundedly many times in this expansion. For
$d\le Z/X^\eta$, the available uniform errors are
sufficient since $\sum 2^l/d\ll_{l,\alpha,t}1$.

For $d>Z/X^\eta$ write $f=d f'$ and remove the last
large prime from $d$. With the other primes and
$f'\le2X^\eta$ fixed, Chebyshev's bound gives at most
$O_\alpha(Z/(L f'\prod_{i<l}q_i))$ choices for that
prime. Also
\begin{equation}\label{eq:harmonic}
        \sum_{f'\le2X^\eta}\frac{R(f')\Bf_j(f')}{f'}
                        \ll 1+\eta L
\end{equation}
for fixed $\eta>0$ and sufficiently large $X$, with
constant independent of $\eta$. Indeed extend to all
integers with prime factors at most $2X^\eta$. The Euler
product without the count is $\ll1+\eta L$ by Mertens'
estimate for split primes. In its probability measure
all primes of $\cS$ are eventually present as trials,
independent with parameters $2/(q+1)$. This proves
\eqref{eq:harmonic}. The boundary contribution divided by
$Z$ is $O(\eta)+o(1)$.

Finally, in $y=\log q/L$ the measure of split primes
with weights $2/q$ converges on compact subintervals of
$(0,\infty)$ to $\dd y/y$. Letting $\eta\downarrow0$
gives in the unsigned case the factor
\[
   \sum_{l\ge0}\frac{(-1)^l}{l!}
   \int_{\substack{y_j>\alpha\\\sum y_j\le t}}
                      \prod_{j=1}^l\frac{\dd y_j}{y_j}
                   =\rho(t/\alpha).
\]
For the identity, scale by $\alpha$ and differentiate in
the new upper bound. On the boundary multiply by the sum
of the variables and use symmetry, cancelling one
denominator. This gives the defining equation, with
initial value one. The signed case has no main term.
\end{proof}

All limits for a stated limiting value of $\log Z/L$ hold
along every sequence in that range. In particular we may
use the result uniformly for $Z=Y_0/Q$, $Q\sim P$.
For $m=m_0=\prod_{q\le R_0}q$, formula \eqref{eq:c}
gives $C_{m_0}\asymp1/\log R_0$ by Mertens' estimate.

\section{From progressions to individual primes}\label{sec:argument}

Fix $R_0\ge2$ and let $g=g_{m_0}$ be the exclusion at the
end of Section~\ref{sec:means}. We will exclude small primes
from both sides of the factorization to avoid small squares.
The following estimate is uniform over the possible sets
of exceptional moduli and root choices in \eqref{eq:mask}.

\begin{prop}\label{prop:transfer}
With $d=(n^2+1)/r$ we have
\begin{equation}\label{eq:transfer}
 \sum_{r\sim Y_0}\sum_{z_0\in\cR(r)} H(r,z_0)
  \abs{\sum_{\substack{n\sim X\\n\equiv z_0\bmod r}}W(d)}
                                      =o(X)
\end{equation}
for each of the weights
\[
 W_0=g(\Bf_b-1),\qquad
 W_1=g\Bf_b\big(F-\rho(1/\alpha)\big),\qquad
 W_2=g\Bf_b\lambda F .
\]
\end{prop}

We first deduce the lower bound from this estimate. The
absolute value in \eqref{eq:transfer} allows any restriction
on the pair $(r,z_0)$. Use
\begin{equation}\label{eq:r}
 r=Q f,\qquad Q\in\cA,\qquad F(f)g(f)=1,\qquad
                   n\equiv\zeta_Q\bmod Q.
\end{equation}
The modulus $Q$ is unique since it is the entire part of
$r$ supported on primes above $X^\alpha$. Also $(Q,f)=1$
and $H(r,n)=\Bf_i(f)/h$. Let $\sum^*$ denote summation over
$r\sim Y_0,n\sim X$, with $r\mid n^2+1$ and
\eqref{eq:r} imposed. We claim
\begin{equation}\label{eq:unsigned}
           \sum{}^* H(r,n)g(d)\Bf_b(d)
                    \gg_{D,\alpha} X/(\log R_0)^2
\end{equation}
for each fixed $R_0$ and all sufficiently large $X$.

To see this use $W_0$ to replace $\Bf_b(d)$ by one at
cost $o(X)$. At each retained root the count with $g(d)$ is
\[
       \frac Xr\prod_{q\le R_0}\left(1-\frac{R(q)}q\right)
                                                     +O_{R_0}(1).
\]
Indeed $r$ is prime to $m_0$. The product is
$\asymp1/\log R_0$ and the error sums to $o(X)$ by
\eqref{eq:mass}. At $r=Qf$ exactly $R(f)$ roots are retained by
the Chinese remainder theorem. For $Z=Y_0/Q$,
Lemma~\ref{lem:means} gives
\[
 \sum_{f\sim Z}\frac{R(f)}f g(f)\Bf_i(f) F(f)
       \gg C_{m_0}\rho\big((1-1/D)/\alpha\big)\gg_{D,\alpha}
                                          1/\log R_0 ,
\]
where the factor $1/f$ can be bounded below by $1/(2Z)$.
Sum with $1/(Qh)$ over $Q\in\cA$ to prove \eqref{eq:unsigned}.

Next $W_1$ inserts $F(d)$ in \eqref{eq:unsigned} with main
factor $\rho(1/\alpha)>0$. Using $W_2$ with the multiplier
$\lambda(r)$ gives
\[
       \sum{}^* H(r,n)g(d)\Bf_b(d) F(d)\lambda(n^2+1)=o(X).
\]
Thus both Liouville signs retain mass $\gg X/(\log R_0)^2$.
There are no prime factors up to $R_0$. By
Lemma~\ref{lem:squares} we can fix $R_0$ so large that
after requiring squarefreeness, both signs still have
mass $\gg X$. We keep $R_0$ fixed from now on.

\subsect{How often can one integer be counted?}
On the squarefree values the lists $S_r,S_d$ are disjoint.
Put
\[
              E=s\log s-u\log u-v\log v
                 =s\left(\log5-\tfrac45\log4\right)>1 .
\]
Simply assigning $b$ of the $i+b$ primes to $d$ would give
$\binom{i+b}b=L^{E+o(1)}$ possibilities. The following
estimate uses the fact that $d$ is in a fixed multiplicative
interval. We prove it in Section~\ref{sec:products}.

\begin{lem}\label{lem:mult}
For every $\eta>0$, from the squarefree incidences above
one can discard incidences of total $H(r,n)\Bf_b(d)$-weight
$o(X)$ so that each $n$ occurs at most $L^{E-1+\eta}$
times among the remaining incidences.
\end{lem}

Each remaining weight equals $1/(h\pi_i\pi_b)$.
It follows for either sign that
\begin{align*}
 \sum_{Q\in\cA}N_\sigma(Q,\zeta_Q;s)
 &\gg_\eta X h\pi_i\pi_b L^{1-E-\eta}\\
 &=X h L^{-I(s)-\eta+o(1)} ,
\end{align*}
since $I(u)+I(v)+E-1=I(s)$. If there are at least $P/L^a$ failing moduli for one sign,
choose a failing root for each and pass to a compatible
subfamily $\cA$ as in Section~\ref{sec:exchange}. The sum
of $1/Q$ over this subfamily is $\asymp_\theta h$, giving
a contradiction on taking $\eta<\xi$. Taking the union over
signs proves Theorem~\ref{th:main} subject to the proposition
and lemma.

\section{A rank bound for products in a moving interval}\label{sec:products}

\begin{proof}[Proof of Lemma~\ref{lem:mult}]
Fix a small $\eta_0>0$.
We may keep at most $\eta_0\ell$ prime factors of $n^2+1$
outside $\cS$, at cost $o(X)$ in the weighted count.
Here we use the squarefree condition. With
$h_0=\flr{\eta_0\ell/2}$, first count sets of $h_0$ primes
up to $\exp(\ell^4)$ using Lemma~\ref{lem:lists}.
Their total proportion is bounded by
$(C\log\ell)^{h_0}/h_0!$, up to errors saving arbitrary
powers of $L$. This follows also by expanding the factorial
moment directly in Lemma~\ref{lem:box}, since the products
are $X^{o(1)}$. This saves more than any powers lost by
using the maximum of the weights.

If at least $h_0$ primes have logarithm above $T$, the
product of the smallest $h_1=\flr{h_0/100}$ is at most
$X^{1/25}$ by averaging logarithms. Impose these primes
on $Nx\,Nz$. For each split prime $q$ there are
$O(q^2)$ successful classes and the density is $O(1/q)$.
The error per class in a covering box is
$O(X^{3/4+o(1)})$ in the sense of an arbitrary fixed
excess in the exponent. The total number of classes is
$\ll X^{3/25+o(1)}$ by summing the products. The volume
term is at most a constant times
$X(C\log\ell)^{h_1}/h_1!$, since
$\sum_{e^T<q\le X^{1/25}}1/q\ll\log\ell$. This proves
the asserted restriction.

\subsect{Typical positions}
Take an integer $J\ge2$ fixed. Split $\cS$ into the blocks
\[
           L^{(j-1)/J}<\log q\le L^{j/J},
                                  \qquad 1\le j\le J.
\]
Write $i_j,b_j$ for the two list counts in block $j$.
By Lemma~\ref{lem:lists}, \eqref{eq:local} and
\eqref{eq:pi}, we may suppose
\[
       |i_j-v\ell/J|+|b_j-u\ell/J|\le 4\ell^{2/3}
                                       \quad(1\le j\le J).
\]
Indeed, in an upper bound we ignore the final smoothness
and squarefree conditions. In the independent model the
mark has mean one and the counts $i,b$ are paid for by
their normalizations. Conditional on the counts we have
harmonic draws. Each block has mass
$1/J+O_J((\log\ell)/\ell)$, so Chebyshev's inequality
suffices. The same comparison permits us to remove any
event on the two lists of conditional probability $o(1)$.

Given typical block counts, label the $i_j+b_j$ positions
in each block independently of their values. Their logarithms
are independent harmonic draws conditioned on the blocks,
up to the negligible repetitions already discussed. For
each such logarithm in block $j$, the probability of falling
in an arbitrary interval of length $C_0$ is
\begin{equation}\label{eq:conc}
                    O_{J,C_0}\big(L^{-(j-1)/J}\big)
\end{equation}
by the upper bound for the number of primes in a fixed
multiplicative interval and the lower endpoint in the block.
A choice for the quotient picks $b_j$ positions there, in
\[
             M_j=\binom{i_j+b_j}{b_j}=L^{E/J+o(1)}
\]
ways by Stirling's formula. We need an upper bound for the
number of choices with sum of logarithms in an interval of
fixed length, uniformly in its centre.

\subsect{Many close sums}
We use the linear algebra of \cite[\S4, in particular
(4.12)--(4.13)]{FGK}. Subtracting the first row amounts
to taking the quotient by the all-ones vector there.
We group columns by block and count rows with a given
number of ones in each block. This will give a moment
bound even though the number of sums in an interval
may itself grow as a power of $L$.

Fix an integer $k\ge2$. Consider $k$ choices, allowing
repetitions, with sums within $C_0$ of the first sum.
Represent each choice by a row of zeros and ones and
subtract the first row from the others. Let $r_j$ be the
rank over $\Q$ of the resulting $k-1$ rows restricted to
blocks $j,\ldots,J$, and let $r_{J+1}=0$.

For a fixed matrix, choose independent columns from right
to left in this block order, adding $r_j-r_{j+1}$ from
block $j$. Complete these pivot columns to a square
nonsingular minor by selecting rows. On fixing all other
logarithms, the closeness conditions confine each pivot
logarithm to an interval of length $O_k(C_0)$.
Indeed the inverse of the minor has entries bounded in
terms of $k$ by the cofactor formula. Independence and
\eqref{eq:conc} give probability
\[
 \ll_{k,J,C_0} L^{-\sum_{j=1}^J(j-1)(r_j-r_{j+1})/J}
                    =L^{-\sum_{j=2}^J r_j/J}.
\]

Conversely, in block $j$ the $k$ original rows belong to an
affine subspace of dimension at most $r_j$. Choose a basis
of at most $1+r_j$ of these rows for their affine span.
Every remaining row has at most $2^{r_j}$ possibilities,
by projecting injectively on at most $r_j$ coordinates of
the span. This gives $O_k(M_j^{1+r_j})$ choices in that
block. For instance, for three rows of rank one after
subtraction, the affine line contains at most two cube
vertices. There are only $O(M_j^2)$ choices for the triple,
compensating for a missing independent restriction on the
sums.

For a fixed rank profile the expected number of close
$k$-tuples is therefore at most
\[
 L^{E+\left(E r_1+(E-1)\sum_{j=2}^J r_j\right)/J+o(1)}
 \ \le\ L^{E+(k-1)(E-1+1/J)+o(1)}
\]
since $E>1$. There are only $O_{k,J}(1)$ profiles,
so the final bound holds for the whole expectation. Any $M$ sums in a common interval of
length $C_0$ give $M^k$ close tuples. Choose $1/J$ and
then $1/k$ smaller than $\eta_0/4$. Markov's inequality
shows that, outside conditional probability $o(1)$, every
interval contains at most $L^{E-1+\eta_0}$ sums. This
property is a function of the observed lists and counts.

\subsect{Returning to $n$}
For a retained integer, the union of the two lists is
$S_{n^2+1}$ and is independent of the choice of divisor.
In applying the bound just proved, group the retained
incidences by their vector $(b_1,\ldots,b_J)$, with
$O_J(\ell^J)$ possibilities. Each nonempty group has the
bound for its common list and prescribed counts. There
are at most $2^{\eta_0\ell}$ choices for the part of $d$
outside $\cS$. Given this part, the condition
$r\sim Y_0$ puts the remaining logarithm of $d$ in an
interval of length $\log 2$. The centre may depend on all
the large primes and on $n$. The simultaneous bound with
$C_0=\log2$ applies to it. Now take
$\eta_0(1+\log2)<\eta$ to finish the proof.
\end{proof}

\section{Removing the test for the large prime}\label{sec:marks}

We turn to Proposition~\ref{prop:transfer}. We use the
cells of \cite[\S13]{Roots}, keeping the large prime in
the weight until we take the variance over a cell. Take smooth
real $U,V$ with support in fixed compact subsets of
$(0,\infty)$ and $V$ nonnegative. It suffices to prove
\begin{equation}\label{eq:square}
 \sum_r V(r/Y_0)\sum_{z_0\in\cR(r)}H(r,z_0)
 \abs{\sum_{n\equiv z_0\bmod r}U(n/X)W((n^2+1)/r)}^2=o(XK).
\end{equation}
Indeed, majorize the interval of $r$ by $V$, apply
Cauchy's inequality with \eqref{eq:mass} and approximate
the interval of $n$ by $U$. The boundary estimate after
\eqref{eq:three} applies before squaring and permits a
fixed transition width tending to zero at the end.

The diagonal of \eqref{eq:square} costs $O(X/\pi_b)=o(XK)$
by \eqref{eq:three}, since $\Bf_b^2=\Bf_b/\pi_b$.
It remains to consider $n,n+kr$ with $1\le k\ll K$.
In each shift $H(r,z_0)=H(r,n)=H(r,n+kr)$.
For $W_0$ each shift gives $o(X)$ uniformly. Indeed, apply
Lemma~\ref{lem:lists} to \eqref{eq:basis}. The conditions
$g(d)g(e)$ are at fixed primes. The three lists in
\eqref{eq:three} are independent to arbitrary logarithmic
precision, independently also of the prescribed lines at primes dividing $Q\in\cA$. Each
factor $\Bf_b-1$ has mean zero in this comparison. This
proves \eqref{eq:square} for $W_0$.

For $W_1,W_2$ a shift costs $O(X)$ in absolute mass by
\eqref{eq:three}. With a smooth cutoff keep $k\ge\delta K$
at cost $O(\delta XK)$, where $\delta>0$ is fixed for now.
By \eqref{eq:recover} the remaining test takes the form
\[
           \Phi(d/Y,e/Y,m/Y,k/K)
\]
for a fixed smooth function supported on a compact subset
of $(0,\infty)^4$. In fact, writing its variables
as $d',e',m',k'$, the arguments of $U,V$ are given by
\[
        n/X=(m'-d')/k',\qquad
        r/Y_0=(d'+e'-2m')/(k')^2,\qquad
        (n+kr)/X=n/X+k'r/Y_0 .
\]
Multiply by compact cutoffs in the first three variables
equal to one on the support. We retain these real formulae
even when the congruence $c=1$ is later removed.

\begin{lem}\label{lem:marks}
Fix $k$ in this range. In the corresponding sum
\[
 \sum_{\substack{\det(x,w)=k,\ c=1\\x,w\ {\rm primitive}}}
             \Phi(d/Y,e/Y,m/Y,k/K) W(d)W(e) H(r,n)
\]
over the orbits of Lemma~\ref{lem:orbits}, for $W=W_1,W_2$,
we may replace $H(r,n)$ by one at cost $o(X)$ uniformly in $k$
and $\cA$.
\end{lem}
\begin{proof}
Require that $S_d,S_e$ be disjoint lists of $b$ primes,
each occurring to exponent one in $de$. Repetitions cost
$o(X)$ on both sides by \eqref{eq:three} and its proof.
For their union $S_*$ and any $b$-element subset $J$
write
\[
    U_J=\prod_{q\in J}q,\qquad
    T_J=\sum_{q\in J}L^{-2}\flr{L^2\log q}.
\]
For a small fixed $\tau>0$ group the assignments by the cells
\[
             \big(\flr{T_J/\tau},\ U_J\bmod k\big).
\]
There are $O_\tau(Lk)$ cells. Fix $S_*$, the parts of $d,e$
outside $\cS$, the inner product $m$ and the cell. If
$J_0=S_d$ is the observed assignment, every $J$ in its
cell gives exactly one orbit by \eqref{eq:move} with
$t_J=U_J/U_{J_0}$ and $c=1$. The product $W(d)W(e)$ is
unchanged. All moved primes are above the fixed cutoff and
below $X^\alpha$, and the two counts are unchanged.
The logarithms of $d,e$ vary by at most
$\tau+O(\ell L^{-2})$.

Complete every group meeting the support, allowing zero
values of $\Phi$. Since $k/K\ge\delta$, for sufficiently
small $\tau$ all completed terms have $n/X,r/Y_0$ in
fixed enlarged compact subsets of $(0,\infty)$. Freeze
$\Phi$ at one value per group at total cost
$O_\delta(\tau X)+o(X)$ by the two positive versions of
\eqref{eq:three}. Write $C$ for the observed cell and $N_C$
for its number of assignments. It remains to estimate
\begin{equation}\label{eq:cell}
       D_C=\frac1{N_C}\sum_{J\in C}
                   \big(A(r_J,n_J)\Bf_i(r_J)-1\big),\qquad
       r_J=t_J^{-1}N\left(z-\frac{t_J-1}k x\right).
\end{equation}
Here $n_J=(m-t_Jd)/k$. This average is the same at each starting point in the
group. By Cauchy's inequality and \eqref{eq:three} without
$H$, it suffices to show
\begin{equation}\label{eq:variance}
       \sum \Bf_b(d)\Bf_b(e)|D_C|^2=o(X)
\end{equation}
in the enlarged ranges with only the stated list restrictions.
No conditions on the new common divisor are imposed in
selecting the original terms.

\subsect{All directions at the large prime}
In the basis \eqref{eq:basis} first observe the two lists
on $d,e$, with the local matrices modulo $q^2$ at active
primes. Sample two independent uniform assignments $J,J'$
from $C$. Write $a_J=(t_J-1)/k$, $y_J=z-a_Jx$ and
$n_J=n-a_J d=x\cdot y_J$ by \eqref{eq:recover}.
For any $p\mid Q$, $Q\in\cA$, we have $t_J$ a unit
and $\det(x,y_J)=1$ modulo $p$. Hence by \eqref{eq:line}
the local test in $A_J=A(r_J,n_J)$ is that $y_J$
lies on the line for $\zeta_p$. This test can be made
on the original basis modulo $p$.

For $J\ne J'$ the two directions of \eqref{eq:cell} differ
at every such prime. Indeed
\begin{equation}\label{eq:difference}
          0<|U_J-U_{J'}|\le\exp(bT)=X^{o(1)}<P^\theta.
\end{equation}
By \eqref{eq:mask}, \eqref{eq:lcm} and the uniform projective
line calculation, in the independent local model
\begin{equation}\label{eq:cross}
 \E A_J=1,\qquad
 \E[A_J A_{J'}]\le
                \begin{cases}1&J\ne J',\\ C_\theta/h&J=J'.\end{cases}
\end{equation}
For $J\ne J'$ a common prime of the two moduli precludes
a double success, since two distinct directions cannot
land on the same line. At such a prime the covariance of
the two indicators is $-1/(p+1)^2$. Coprime moduli give
independent tests. For a repeated assignment the joint
probability is $w_{[Q,Q']}$ before normalization. This
proves \eqref{eq:cross}. Lemma~\ref{lem:lists} allows
precisely the extra tests in the expansion of this second
moment. We do not condition the original matrices on a
successful large-prime test before computing the variance.

\subsect{At the intermediate primes}
We next compute the moments of $\Bf_i(r_J)$ given the lists,
averaging over their active lifts. At an inactive $q\in\cS$,
$t_J$ is a unit. The direction in \eqref{eq:cell} differs
from both $x$ and $x+kz$, since $k,t_J$ are units.
Imposing inactivity of the first two directions changes
its hit probability to $2/q+O(q^{-2})$ by \eqref{eq:local}.
For $J\ne J'$ the two new directions differ except possibly
at divisors of $U_J-U_{J'}$. These exceptions cost
$O(L\exp(-\ell^4))$ in reciprocal sum by
\eqref{eq:difference}. Elsewhere the joint hit probability
is $O(q^{-2})$, also conditional on inactivity. The two
new lists there may thus be replaced by independent trials.
This is the second observation in Lemma~\ref{lem:lists}.

At an active $q$ we use instead
\[
                  k^2r_J=t_J d+e/t_J-2m .
\]
Suppose $q\parallel d$, $q\nmid e$. Then $m^2\equiv-k^2\bmod q$.
Conditional on the isotropic line of $x$, $m\bmod q$ is
fixed and $e\bmod q$ is uniform among units. Indeed in
coordinates in which the norm is the product of two
independent linear forms, $x$ has one zero coordinate.
The determinant fixes one coordinate of $w$ given $x$ and
the other runs over nonzero residues. The condition on
the lift has the same proportion for every $w$, and
$d/q$ is uniform among units on the retained lifts.
For the latter assertion add $q$ times a multiple of $w$
to $x$ modulo $q^2$, which changes $d/q$ by a multiple of
$2m$, a unit. This change preserves the determinant and
the uniform measure, since $k$ is a unit. If $q$ stays in
$d$, the new unit term in the displayed formula is a known
multiple of $e$. If $q$ moves, it is a known multiple of
$d/q$. Thus each new hit has probability $O(1/q)$.
The argument with $d,e$ reversed is identical upon
reversing the determinant sign. Here the assignments
depend only on the lists, so we are free to average over
these lifts.

It follows that, up to $O_B(L^{-B})$ for every $B$, the
single mean of $\Bf_i$ is one, the cross moment is one for
distinct assignments and the second moment is $1/\pi_i$
for a repeated one. Restoring the active primes as fresh
trials costs $O(\ell e^{-\ell^4})$ before normalization.
All errors allow multiplication by fixed powers of $L$.

\subsect{Averaging over the observed cell}
The large primes are independent of these local calculations.
Thus by \eqref{eq:cross} the conditional upper bound for
the mean square in \eqref{eq:variance} is
\[
             \ll \frac1{h\pi_i N_C}+O_B(L^{-B}),
\]
since $h=O(1)$ and the distinct assignments contribute at
most the negligible error after centering. The two observed
lists, with their counts paid for by $\Bf_b(d)\Bf_b(e)$,
have the law of two independent lists at the precision
already stated. Given their union and disjointness the
observed assignment is uniform among all $\binom{2b}{b}$
possibilities. Therefore
\[
 \frac1{h\pi_i}\E\left(\frac1{N_C}\,\middle|\,S_*\right)
 \ll_\tau \frac{Lk}{h\pi_i\binom{2b}b}
 \le L^{1+\beta+a+I(v)-2u\log 2+o(1)}=o(1).
\]
In fact the mean of $1/N_C$ counts nonempty cells divided
by the number of assignments. This proves \eqref{eq:variance}
by Lemma~\ref{lem:lists} in the original enlarged ranges.
All frozen signs and size conditions were removed in the
positive upper bound before applying that lemma. Letting
$\tau\downarrow0$ proves the assertion.
\end{proof}

\section{Removing a residue of the second vector}\label{sec:residues}

After Lemma~\ref{lem:marks} the weight is a product on the
two columns. There is still a condition on the pair, namely
$w\equiv x\bmod k$. To separate the two columns we must
replace its part of growing odd modulus by a density.
This is a second use of \eqref{eq:move}, now allowing the
residue $c$ to change as in \cite[\S14]{Roots}.

Write $k=k_0 k_1$ with $k_0$ a power of two and $k_1$ odd.
Keep $k_0\le R_1$ for fixed $R_1$. Larger $k_0$ cost
$O(XK/R_1)$ in the original sum with $c=1$, by the
per-shift bound \eqref{eq:three}. Recall that
$\delta K\le k\ll K$.

\begin{lem}\label{lem:projection}
In the sum of Lemma~\ref{lem:marks} without $H$, retain
$c=1\bmod k_0$ and replace $\ind_{c=1\bmod k_1}$ by
$1/\varphi(k_1)$. The total error over the retained $k$
is $o(Y)$ for fixed $R_1,\delta$.
\end{lem}
\begin{proof}
Use the two positive measures given by
$\Bf_b(d)\Bf_b(e)$ for $c=1$, or for all primitive pairs
with weight $1/\varphi(k_1)$. Their masses in enlarged
compact ranges are $O(Y/k)$ and $O(Y/\varphi(k_1))$
respectively by Section~\ref{sec:lists}. Both sum to $O(Y)$
with constants depending on $R_1,\delta$. For the latter
bound use
\begin{equation}\label{eq:totient}
      \frac{k_1}{\varphi(k_1)}
          =\sum_{f\mid k_1}\frac{\mu^2(f)}{\varphi(f)},
             \qquad \sum_{f\ge1}\frac1{f\varphi(f)}<\infty .
\end{equation}
As before, repetitions and intersections of the lists in
$\cS$ cost $o(Y)$ in total.

Keep the data of the preceding exchange except for the
residue of the product. Instead fix just the logarithmic
cell $j=\flr{T_J/\tau}$ and the invariant
\[
                        c U_{J_0}\bmod k .
\]
All assignments in the cell are allowed with their new
residues, prior to imposing the congruence in the lemma.
Freeze the smooth function as before, now on enlarged
compact ranges for $d/Y,e/Y,m/Y$ only. The cost in the
two measures is $O_{\delta,R_1}(\tau Y)+o(Y)$.
For fixed positions let $\pi_{j,r,t}$ be the probability
for a uniform $b$-element subset of the $2b$ positions
to lie in cell $j$ and have $U_J$ congruent to
$r\bmod k_0$ and $t\bmod k_1$. Here $r,t$ range over units.
Use $\pi_{j,r}=\sum_t\pi_{j,r,t}$, $\pi_j'=\sum_r\pi_{j,r}$,
and
\[
                  E_{j,r,t}=\abs{\pi_{j,r,t}
                                   -\pi_{j,r}/\varphi(k_1)} .
\]
We claim for independent harmonic draws, uniformly in $k$,
\begin{equation}\label{eq:variation}
                       \E\sum_{j,r,t}E_{j,r,t}=o(1).
\end{equation}

Fix sufficiently small $\nu>0$. For complete bins
$[l,l+L^{-2})$ of logarithms above $L^\nu$ in the range
\eqref{eq:list}, use the Siegel--Walfisz theorem and
partial summation. For each reduced residue $a_0$ modulo
$m_1=\operatorname{lcm}(4,k)$ with $a_0\equiv1\bmod4$,
\[
 \sum_{\substack{l\le\log q<l+L^{-2}\\q\equiv a_0\bmod m_1}}\frac1q
 =\frac1{\varphi(m_1)}
       \int_l^{l+L^{-2}}\frac{\dd y}{y}+O_{B,\nu}(L^{-B})
\]
for every fixed $B$. Indeed $m_1$ is bounded by a fixed
power of $l$. There are $O(L^3)$ bins and polynomially
many residues in $L$. Thus in total variation we may take
the residues modulo $k_1$ of all these draws to be
independent uniform units, independently of the rounded
logarithms and the residues modulo $k_0$. The endpoints
cutting bins may be left out. By \eqref{eq:list} and
Chebyshev's inequality, at most $(2u+1)\nu\ell$ draws
are left unrandomized with probability $1-o(1)$.

Condition on the rounded logarithms, all residues at $k_0$
and those at $k_1$ for the remaining draws. When expanding
the sum of the $E_{j,r,t}^2$, two assignments in the same
$(j,r)$ give the difference between their probability of
agreement modulo $k_1$ and $1/\varphi(k_1)$. As soon as
they differ at one randomized position this is zero since
the quotient of their products is uniform. Thus on typical
counts the conditional expected sum of squares is at most
\[
                   2^{(2u+1)\nu\ell}\Big/\binom{2b}{b}.
\]
There are $O_\tau(Lk)$ entries. By \eqref{eq:margin} and
Cauchy's inequality this proves \eqref{eq:variation} on
taking $\nu$ small. The exceptional lists cost $o(1)$
since the sum of absolute differences is at most two.

\subsect{Using the full residue average}
It remains to justify the use of \eqref{eq:variation}
at the prescribed residue. Put $t_*=c U_{J_0}\bmod k_1$.
After freezing, the difference per assignment averaged
in its group is bounded in absolute value by a constant
times $\Bf_b(d)\Bf_b(e)$ times
\begin{equation}\label{eq:cost}
                  \frac1{\pi_j'}\sum_r E_{j,r,t_*}.
\end{equation}
Indeed, the condition at $k_0$ selects a single $r$,
and that at $k_1$ selects $t_*$. Charge \eqref{eq:cost}
to every observed assignment. This quantity is bounded by
two and depends only on the lists and $c\bmod k_1$.
In the box upper bound we can drop primitivity of $w$,
keeping only that $c$ is a unit modulo $k_1$. The multiple
is uniform over all $k_1$ residues in the box model.
For fixed $J_0$ multiplication by $U_{J_0}$ permutes
the units. Thus summing over the multiple gives
$1/k_1$ times the sum over $t_*$. Now the observed cell
has probability $\pi_j'$, cancelling the denominator.
Indeed Lemma~\ref{lem:lists} applies to the bounded charge
before this calculation, and the two normalized counts
give uniform assignment conditional on the union of the
lists. The total cost for fixed $k$ is at most
\[
    \ll \frac Y{k_1}\E\sum_{j,r,t} E_{j,r,t}
                        +O_B(YL^{-B}).
\]
Summing and then sending $\tau$ to zero proves the lemma.
\end{proof}

\subsect{The remaining estimate}
Use \eqref{eq:totient} and truncate to $f\le R_2$. The
tail is
\[
             \ll_{\delta,R_1}Y\sum_{f>R_2}\frac1{f\varphi(f)}
\]
by the unrestricted $O(Y)$ bound per determinant before
multiplication by $1/k_1$. With $k_0,f$ fixed, the
conditions $2^{\nu_2(k)}=k_0$, $f\mid k_1$ and
$w\equiv x\bmod k_0$ are congruences on the vectors at
a fixed modulus. Absorb $k_0/(k/K)$ into the smooth
function and take out $1/K$. It now suffices to prove
\begin{equation}\label{eq:pair}
 \sum_{x,w} W(Nx)W(Nw)
    \Phi_1(Nx/Y,Nw/Y,(x\cdot w)/Y,\det(x,w)/K)
                                    =o(KY)
\end{equation}
on primitive vectors with any fixed residue conditions,
for $W=W_1,W_2$ and a fixed smooth function supported on
a compact subset of $(0,\infty)^4$. Here we count
vectors before dividing by four. Once \eqref{eq:pair} is
proved, first take $X\to\infty$, then $R_2,R_1\to\infty$
in that order and finally $\delta\downarrow0$. This gives
\eqref{eq:square}, since $Y=XK$.

\section{Angular sums of primitive Gaussian integers}\label{sec:angles}

We work with angles on the circle of length $2\pi$. For a
fixed integer $m_1\ge1$ specify one residue of $z\in\Z[\mathrm i]$
modulo $m_1$. With $Z\asymp Y$, $1\le c_1\le2$, write
\[
          S_h=\sum_{\substack{z\ {\rm primitive\ in\ the\ class}\\
                           Z<Nz\le c_1Z}} W(Nz)e^{\mathrm i h\ang z}.
\]

\begin{prop}\label{prop:angle}
For $W=W_1,W_2$ and fixed $C>0$ we have
\begin{equation}\label{eq:angle}
                       \sum_{|h|\le CX}|S_h|^2=o(Y^2).
\end{equation}
On any interval of frequencies of length $X$ the bound
$O(Y^2)$ holds.
\end{prop}

To see why this suffices for \eqref{eq:pair}, take the
positive small angle $\theta=\ang w-\ang x$ modulo $2\pi$.
On the support of the pair sum, $m=x\cdot w>0$ and
\[
   \frac mY=\frac{\sqrt{de}}Y+O(X^{-2}),\qquad
   \frac{\det(x,w)}K=\frac{\sqrt{de}}Y\,X\theta+O(X^{-2}).
\]
The converse restriction to $\theta=O(1/X)$ gives
$|\det(x,w)|\ll K$. For our tests the scaled gap is bounded
away from zero. By the pair bound after \eqref{eq:mass},
the error on replacing the coordinates in the smooth test
is $O(KY X^{-2})$. Approximate $d/Y,e/Y$ in that test by
steps of mesh $\eta$, at cost $O(\eta KY)$. Keep the exact
norm ranges in the sums, subdividing into intervals with
endpoint ratio at most two. We are left with smooth compactly
supported gap tests $\Phi_2(X\theta)$ periodized on the circle.
Their Fourier coefficients are
\[
     \frac1{2\pi X}\int_\R \Phi_2(t)e^{-\mathrm i h t/X}\dd t
                       \ll X^{-1}(1+|h|/X)^{-3}.
\]
For each pair of residue classes apply Cauchy's inequality
with \eqref{eq:angle} up to $CX$. On the tail use the
second assertion of the proposition on successive blocks.
Since $Y^2/X=KY$, we obtain \eqref{eq:pair} by letting
$X\to\infty$, then $C\to\infty$ and finally $\eta\downarrow0$.

\subsect{A bound on arbitrary frequency intervals}
The proof of the proposition uses the method of Matom\"aki
and Radziwi\l\l{} \cite[\S5]{MR}, in the angular setting of
J\"arviniemi and Ter\"av\"ainen \cite[\S\S2--3]{JT}.
For the rare weights we need the two-vector version of the
large sieve from \cite[\S10]{Roots}. We give it with the
lengths required here.

\begin{lem}\label{lem:band}
Take primitive Gaussian integers $z$ with $V<Nz\le 2V$,
$X^{4/5}\le V\le X^{6/5}$, and $|a_z|\le\Bf_b(Nz)$.
If $\cI$ is an interval of integers of length $J_1\ge1$
with $V/J_1\le L^{C_2}$ for fixed $C_2$, then
\begin{equation}\label{eq:band}
     \sum_{h\in\cI}\abs{\sum_z a_z e^{\mathrm i h\ang z}}^2
                      \ll V^2+J_1V/\pi_b .
\end{equation}
A bounded shift of the count $b$ with the original
denominator $\pi_b$ is allowed. The same bound holds on
primitive ideals with the character
$\psi((z))=\exp(4\mathrm i\ang z)$ to the power $h$.
\end{lem}
\begin{proof}
The ideal version follows by choosing a generator for each
ideal and keeping multiples of four among the frequencies.
Distinct primitive rays up to norm $2V$ have spacing
$\gg1/V$ on the circle by their nonzero determinant,
or are opposite. Thus the additive large sieve \cite{MV}
gives for arbitrary coefficients up to norm $2V$
\begin{equation}\label{eq:spacing}
       \sum_{h\in\cI}\abs{\sum_z a_z e^{\mathrm i h\ang z}}^2
                  \ll(V+J_1)\sum_z |a_z|^2 .
\end{equation}
Here the sum of squares is $\ll V/\pi_b$ by
Lemma~\ref{lem:means} without smoothness. Uniformity for
the indicated range follows by taking subsequences of
$\log V/L$. This suffices if $J_1\ge V$.

Otherwise absorb the centre of the frequency interval in
the coefficients. Integrate the square of a moving sum
in angle of width $1/(4J_1)$ over the circle.
The corresponding interval Fourier coefficients have
modulus $\gg 1/J_1$ on the required frequencies.
Parseval bounds the left of \eqref{eq:band} by
\[
        \ll J_1\sum_{|\ang z-\ang w|_{2\pi}\le 1/(4J_1)}
                                                |a_z a_w| ,
\]
where $|\cdot|_{2\pi}$ is distance to $2\pi\Z$.
Equal vectors cost $O(J_1V/\pi_b)$. All other determinants
have absolute value between 1 and $O(V/J_1)$.
At each, the pair bound following \eqref{eq:mass}, with
columns interchanged for negative sign, gives $O(V)$ before
the factor $J_1$. This proves \eqref{eq:band}.
\end{proof}

We record when the $V^2$ term in \eqref{eq:band} is $o(V^2)$
on restricted supports. This holds for norm intervals of
relative length $o(1)$, by the grid on the first norm in
the same matrix count. Equivalently one can first enlarge to
a fixed small relative length and then send it to zero.
It holds if a prime of a range tending to infinity below
$e^T$ occurs squared in the norm. Indeed on the first column
the local square has density $O(q^{-2})$ even if $q$ divides
the determinant. At primes in $\cS$ use the lists with
counts shifted by at most one as in Lemma~\ref{lem:squares}.
At primes outside $\cS$ use the first-column test,
independently of the two lists. In particular these bounds
apply to the three ranges in Section~\ref{sec:ranges}.
The analogous bound for absence of primes is given there.

\subsect{From residue classes to ideals}
Factor $(z)=\rd\ra$ with $\rd$ supported on prime ideals
above $m_1$ and $(N\ra,m_1)=1$. Both ideals are primitive
and their rational norms are coprime. For fixed $\rd$,
choose one generator $z_0$ and write $z=z_0y$. If
$N\rd$ has a prime dividing $m_0$, the weight vanishes.
Otherwise it does not affect $g,\Bf_b,F$ for large $X$,
and contributes only a fixed sign to $\lambda$.
Put $V=Z/N\rd$. We may take $N\rd$ bounded by a fixed
cutoff and let the cutoff grow afterwards. Indeed, for
$N\rd\le X^{1/10}$ the Euclidean norm over $|h|\le CX$
of the sum for each $\rd$ is
\[
                        \ll V+\sqrt{XV/\pi_b}
\]
by Lemma~\ref{lem:band}. The sum of $(N\rd)^{-1/2}$
converges and $X/(Y\pi_b)\to0$. For $N\rd>X^{1/10}$
use \eqref{eq:spacing} and the trivial coefficient bound,
giving $O((V+\sqrt{XV})/\pi_b)$ if $2V\ge1$. The sum
of $(N\rd)^{-1/4}$ converges as well, so the latter tail
is $o(Y)$.

For fixed $\rd$ expand the condition on $z_0y$ in characters
$\chi_1$ of the units modulo $m_1\Z[\mathrm i]$, since $y$
is a unit there. This includes the case where the original
residue of $z$ is a nonunit. Summing over the four associates
gives zero unless
$\chi_1(\epsilon)\epsilon^h=1$ for each Gaussian unit
$\epsilon$. In that case the expression
\[
       \Psi_h((y))=\chi_1(y)e^{\mathrm i h\ang y},
              \qquad h=h_0+4j,\quad 0\le h_0<4,
\]
is an ideal character with $\Psi_h=\Psi_{h_0}\psi^j$.
The harmless phase from $z_0$ is outside the sum.
We have only finitely many classes of frequencies and
characters. At $h=0$ with $\chi_1$ principal,
Lemma~\ref{lem:means} at $t=1$ with $m=m_0m_1$ gives $o(V)$
for either weight. For the other frequencies we now prove
\begin{equation}\label{eq:ideals}
   \sum_{\substack{|h|\le CX,\ h\equiv h_0\bmod4\\
                   \Psi_h\ {\rm nonprincipal}}}
   \abs{\sum_{\substack{V<N\ra\le c_1V\\
                    \ra\ {\rm primitive},\ (N\ra,m_1)=1}}
         W(N\ra)\Psi_h(\ra)}^2=o(V^2)
\end{equation}
for fixed $m_1$, $V\asymp Y$. This will prove
Proposition~\ref{prop:angle}, since the bound for arbitrary
blocks follows directly from \eqref{eq:band}.

\section{Removing one prime in three different ranges}\label{sec:ranges}

In \eqref{eq:ideals} let $S(j)$ denote the inner sum.
When a prime is removed from an ideal, the shorter
remaining sum may cost more in the mean square. We first
use very small primes so that \eqref{eq:band} still gives
the square of the remaining length. Where the small prime
sum is large, we use a high power of it to pay for removing
a larger prime instead. We follow \cite[\S11]{Roots},
with a fixed modulus, without presupposing the presence of
any small factors.

\subsect{Three approximations}
Use the following ranges of split prime ideals $\rp$,
specified by their rational prime norm $q$.
\begin{equation}\label{eq:ranges}
\begin{array}{ll}
 \cP_1:& \ell^{3/10}<\log q\le\ell^{3/5},\\
 \cP_2:& \ell^2<\log q\le\ell^3,\\
 \cP_3:& L/\ell^{12}<\log q\le L/\ell^7.
\end{array}
\end{equation}
All these primes eventually avoid $m_0m_1$ and are below
$X^\alpha$. Only the third range is in $\cS$.
In the band estimate \eqref{eq:band}, absence of any
one of the ranges from the primitive ideal makes the
$V^2$ term $o(V^2)$. Indeed for the first two ranges
use the uniform primitive first column in the
determinant count. By Lemma~\ref{lem:lists} the absence
probability is the product of $1-2/(q+1)$ there up to
negligible error, independently of the two lists on
$\cS$. This tends to zero by Mertens' estimate. For
the third range, in the first list conditioned to have
size $b+O(1)$ the absence probability by harmonic draws is
\[
   \left(1-\frac{5\log\ell+o(1)}{\Lambda}\right)^{b+O(1)}
                            +o(1)=o(1).
\]

Fix one range $\cP_l$ and let $w_l(\ra)$ count its distinct
prime ideal divisors. Partition the logarithms in this range
into intervals of length $\delta_0=\ell^{-2}$, allowing
the last to be shorter. Index them by the lower endpoint
$B$ in norm. Let $P_B(j)$ be the sum of $\Psi_h(\rp)$ over
that part. Define $R_B(j)$ on primitive ideals $\rr$
coprime to $m_1$ with $V/B<N\rr\le c_1 V/B$. Use
$\Psi_h(\rr)$ times $W(N\rr)/(1+w_l(\rr))$. Two
changes to the weight account for the removed prime.
\begin{itemize}
\item for $W_2$ multiply by $-1$,
\item for $\cP_3$ replace $\Bf_b$ by
$\ind_{\omega_*=b-1}/\pi_b$ in either weight.
\end{itemize}
For each of the three ranges separately we have
\begin{equation}\label{eq:remove}
                 \norm{S-\sum_B P_B R_B}_2=o(V)
\end{equation}
in the Euclidean norm over the frequencies in \eqref{eq:ideals}.

Indeed on a primitive product $\ra=\rp\rr$ with the
removed prime occurring once, the new weight equals the
old weight divided by $w_l(\ra)$ whenever the norm tests
agree. Summing over choices recovers the weight by the
prime-divisor identity of Ramar\'e. On primitive products,
errors are supported on the two norm boundaries of relative
width $O(\delta_0)$, a repeated prime in the range, or
absence of the range. Each removal has denominator at
least $w_l(\ra)$. Thus the total error coefficients are
bounded by a constant times $\Bf_b$ and versions with a
bounded shift in the count. The restricted-support bounds
for \eqref{eq:band} prove \eqref{eq:remove} for these errors
since $X/(V\pi_b)=o(1)$.

For nonprimitive products write $\rp\rr=(q)\rb$ with
$\rb$ primitive. This follows by stripping the conjugate
prime from $\rr$. For each $q,\rb$ there are at most two
choices of $\rp$ and the partner is determined. The
coefficients on $\rb$ obey the same bounds with shifted
indices. The factor $\Psi_h((q))$ is constant in $j$.
For $\cP_1$, $q^2=L^{o(1)}$, so \eqref{eq:band} at scale
$V/q^2$ bounds the norm for each $q$ by $O(V/q^2)$
using \eqref{eq:margin}. For the other two ranges
\eqref{eq:spacing} and Lemma~\ref{lem:means} give the bound
\[
               \ll\frac{V}{\sqrt{\pi_b}}
                    \left(\frac1{q^2}+\frac1q\sqrt{\frac XV}\right).
\]
Here $q>e^{\ell^2}$ and $\sum 1/q\ll\ell$, so the sum of
these norms is $o(V)$. This proves \eqref{eq:remove}.

\subsect{A high power}
Let $P(j)$ be a sum with character $\psi^j$ and coefficients
of modulus at most one over prime ideals of split prime norm
in $(B,2B]$. Let $R(j)$ be a sum with this character over
primitive ideals of norm at most $U$ with coefficients of
modulus at most one. For each integer $l\ge1$ with
$Z'=B^l U\ge V$,
\begin{equation}\label{eq:power}
 \sum_{|j|\le V}|P(j)^l R(j)|^2
       \ll (Z')^2\exp(O(l\log(2l)))(1+l\log(2B))^2.
\end{equation}
To verify this, group a product $\ra\rr=(a)\rb$ with $\ra$
a product of $l$ primes and $\rr,\rb$ primitive, by $\rb$,
since $\psi((a))=1$. Multiplication by $\ov\ra$ shows
$a\mid N\ra$ by primitivity of $\rr$. Thus $a\le(2B)^l$
and the number of prime ideal factors of $(a)$ in the range
is $O(l)$. If $\nu(\rb)$ counts distinct prime ideal divisors
of $\rb$ in the range, each coefficient at $(a)\rb$ is at
most $(C l+\nu(\rb))^l$ in modulus. Indeed each ordered
choice fixes $\rr$. Expanding in squarefree ideal divisors
and counting multiples shows
$\sum_{N\rb\le Z''}\exp(\nu(\rb))\ll Z''$ for $Z''\ge1$,
since the prime reciprocal sum in the dyadic range is bounded.
Hence the squared coefficient bounds sum to
$O(Z''(C'l)^{2l})$ using $x^{2l}\le(2l)!\exp x$.
Cauchy's inequality on $a$, with weights $1/a$, bounds
the squared grouped coefficients in sum by
\[
  \ll (1+l\log(2B))
        \sum_{a\le(2B)^l}a\,\frac{2^lZ'}{a^2}(C'l)^{2l}.
\]
Now \eqref{eq:spacing} up to norm $2^l Z'$ proves
\eqref{eq:power}.

\subsect{Selecting the approximation at each frequency}
Use the two estimates of Section~\ref{sec:prime} below and
choose $0<4\theta<\eta$ with $\eta$ as in
Lemma~\ref{lem:sparse}. If $|P_B(j)|\le B^{1-\theta}$ on
every interval of $\cP_1$, use \eqref{eq:remove} there.
The norm of $R_B$ over all the required frequencies is
$O(V/B)$ by \eqref{eq:band} since $B=L^{o(1)}$.
The factor $\exp(-\theta\ell^{3/10})$ pays for all
$\ell^{O(1)}$ intervals. The norm is thus $o(V)$ on
these frequencies.

On the remaining frequencies use $\cP_2$ if
$|P_B(j)|\le B^{1-2\theta}$ for every one of its intervals.
Fix a failing interval $B_0$ in the first range and an
interval $B$ of the second. For
$l=\lceil\log B/\log B_0\rceil$ we have
\[
   |P_B(j)R_B(j)|
    \le B^{1-2\theta}B_0^{-l(1-\theta)}
                          |P_{B_0}(j)^l R_B(j)|.
\]
Apply \eqref{eq:power} with $U=2V/B$, allowing the coefficient
bound $O(1/\pi_b)$ for $R_B$. Here $|j|\le V$ and
$B\le B_0^l\le BB_0$. After division by $V^2$ the sum of
squares for these intervals is bounded by
\[
       \exp\{-2\theta\log B+2\theta\log B_0+
                               O(l\log(2l)+\ell)\}.
\]
This suffices after summation since
$l\log(2l)\ll(\log B)\log\ell/\ell^{3/10}$ and
$\log B\ge\ell^2$.

Finally suppose a second-range interval also fails.
Apply \eqref{eq:power} to it with $R=1$ and
$l=\lceil\log V/\log B\rceil$. We have
$B^l=V^{1+o(1)}$ and $l\log(2l)=o(\log V)$, so there
are at most $V^{4\theta+o(1)}$ such frequencies even
after taking the union over intervals. On this set use
\eqref{eq:remove} in $\cP_3$. For each interval
Lemma~\ref{lem:sparse} gives $\norm{R_B}_2\ll V/(B\pi_b)$
on the set, as $B=V^{o(1)}$. Lemma~\ref{lem:prime} gives
$P_B(j)\ll_A B L^{-A}$ for each fixed $A$, which pays
for $1/\pi_b$ and all $O(L\ell^2)$ intervals.
This proves \eqref{eq:ideals}.

\section{Sparse frequencies and a prime estimate}\label{sec:prime}

We supply the two estimates used at the last stage. The
first is an angular large sieve for a sparse set of
frequencies, in the form of \cite[Lemma~5.2]{Farey}.

\begin{lem}\label{lem:sparse}
For an absolute $\eta>0$, $V^{9/10}\le Z\le V$ and
$\cT\subset[-V,V]\cap\Z$ of size at most $V^\eta$,
\[
 \sum_{j\in\cT}\abs{\sum_{Z<N\ra\le2Z}a_\ra\psi^j(\ra)}^2
                         \ll Z\sum_{Z<N\ra\le2Z}|a_\ra|^2
\]
for arbitrary coefficients on integral ideals.
\end{lem}
\begin{proof}
By duality use all lattice points of the annulus, dividing
by four. The diagonal of the frequency Gram matrix is
$O(Z)$. Off the diagonal the entries are sums of
$e^{\mathrm i h\ang z}$ with $0<|h|\le8V$.
For $|h|\le Z^{1/4}$, replacing the sum by the area integral,
which is zero, costs $O((1+|h|)\sqrt Z)$ by the boundary
length and the gradient bound.

For larger $|h|$ the third derivative of $h\ang z$ on
a horizontal line has absolute value
$2|h|(Nz)^{-3/2}|\sin(3\ang z)|$. Remove
$|\sin(3\ang z)|\le Z^{-1/16}$ at cost
$O(Z^{15/16}+\sqrt Z)$ points. On dyadic ranges of the
angular factor the derivative is comparable in modulus to
some $\lambda_0$ with
\[
           Z^{-3/2+3/16}\ll\lambda_0\ll Z^{10/9-3/2}.
\]
There are boundedly many intervals per line per range.
The third derivative test gives on each
$O(Z^{1/2}\lambda_0^{1/6}+Z^{1/4}\lambda_0^{-1/6})$.
Indeed difference with parameter
$\flr{\lambda_0^{-1/3}}$ and use the second derivative
test at shift $s$ with size $s\lambda_0$, using the
trivial bound for shorter intervals. Summing over
$O(\sqrt Z)$ lines and logarithmically many ranges gives
a fixed power saving on $Z$. With $\eta$ sufficiently
small the absolute row sums are $O(Z)$, as required.
\end{proof}

\begin{lem}\label{lem:prime}
With the characters of \eqref{eq:ideals}, for
$\log B\ge L/\ell^{12}$, $B<B'\le 2B\le4X$, one has
\[
 \sum_{\substack{B<N\rp\le B'\\ N\rp\ {\rm a\ split\ prime}}}
                          \Psi_h(\rp)\ll_{A,m_1,C} B L^{-A}
\]
for any fixed $A>0$.
\end{lem}
\begin{proof}
Use the zero-free strip in Appendix~\ref{sec:strip} with
$\delta=\ell^{16}/L$. Up to height $L^H$, $H$ a large
fixed constant, the logarithmic derivative is $O(L^3)$
for $\Re s\ge1-\delta/100$. Indeed use disks of radius
$\delta/12$ about real part $1+\delta/40$. The central
logarithm given by the Euler product is $O(\ell)$,
and its real part is bounded above by $O_H(L)$ on the
disks by the bounds in the appendix. Borel--Carath\'eodory
and Cauchy's inequality give the assertion in disks of
half that radius. Further right use the Euler product.

Smooth both ends of the interval on scale $B L^{-A_1}$
for $A_1>A+4$. In the ideal von Mangoldt sum the change is
$\ll (B L^{-A_1}+\sqrt B)L$ by counting lattice points,
which also suffices directly for shorter intervals.
The Mellin transform of the normalized cutoff on
$1/2\le\Re s\le2$ is
$\ll_j L^{jA_1}(1+|\Im s|)^{-j}$ for each fixed $j\ge0$.
Use Mellin inversion with the negative logarithmic
derivative at $1+1/L$ and shift to $1-\delta/100$
up to height $L^H$ with $H>2A_1+A+12$.
The bound with $j=2$ makes the tails and horizontal
integrals $O(B L^{-A-2})$. The new vertical line
saves $\exp(-\ell^4/100)$ against powers of $L$.
Prime powers and prime ideals of degree two together
cost $O(\sqrt B L^2)$. Partial summation proves the lemma.
\end{proof}

\appendix
\section{A zero-free strip including odd angular frequencies}\label{sec:strip}

This appendix supplies the analytic input for
Lemma~\ref{lem:prime}. We include the proof for the precise
convention on generators used here. In particular
$y\equiv1\bmod m_1$ allows negative rational $y$, on
which $e^{\mathrm i h\ang y}$ may be $-1$. For stronger
zero-free regions see Coleman \cite{Coleman} and compare
the normalization in \cite[\S1.1 and Theorem~2.5]{KOP}.
We specialize the argument of \cite[Appendix~A]{Roots}
to the Gaussian field and fixed modulus.

All ideal series below omit primes above $m_1$.
Let $\Psi=\Psi_h$ be nonprincipal as in Section~\ref{sec:angles},
$|h|\le CX$, and fix $H>0$. Put
\[
           \delta=\ell^{16}/L,\qquad
           W_*=\exp(L/\ell^{18}),\qquad r_*=1/\log W_*.
\]
We show that for sufficiently large $X$,
\begin{equation}\label{eq:zerofree}
             L(s,\Psi)\ne0\qquad
    (\Re s\ge1-\delta/10,\quad |\Im s|\le 2L^H).
\end{equation}

\subsect{A polynomial estimate}
Write $e(t)=\exp(2\pi\mathrm i t)$. For clarity we keep the
dependence on the degree. Let $J_{s,d}(U)$ count solutions
of the equal power sums of orders $1,\ldots,d$ for two lists
of $s$ integers each in $[1,U]$. Write $D_0=d(d+1)/2$.
For $d\ge2$ there exists $s\ll d^2\log(2d)$ such that
\begin{equation}\label{eq:moment}
        J_{s,d}(U)\le\exp(O(d^{10})) U^{2s-D_0+10^{-4}}.
\end{equation}
We recall the elementary iteration of Vinogradov's method.
For more precise quantitative estimates see
\cite[Theorem~3]{FordInt}.

Start at $s=D_0$ with defect $\Delta=D_0$ in place of
$10^{-4}$. A step adding $d$ to $s$ multiplies the defect
by $1-1/d$. To verify the step, if the first list in a
solution at $s+d$ has fewer than $d$ distinct terms, it
costs at most $U^{d-1}d^{s+d}$. Given $s$ entries of
the other list, the remaining $d$ are fixed up to permutation
by Newton's identities. This is admissible since $s\ge D_0$.

Otherwise select $d$ distinct entries. Some prime $p$ among
the first $d^3+1$ primes above $\max(d,U^{1/d})$ separates
them modulo $p$, by considering the product of their
differences. We may assume $U>\exp(10d^4)$, so
$p\le\exp(O(d^3))U^{1/d}\le U$ by Bertrand's postulate.
Let $f=\sum_{n\le U} e(\sum_{j=1}^d\theta_j n^j)$ and
let $F_p$ be $f^d$ restricted to tuples separated modulo
$p$. For fixed positions and prime the number of solutions
is at most
\[
        J_{s+d,d}(U)^{1/2}
                  \left(\int_{\T^d}|F_p|^2|f|^{2s}\right)^{1/2}
\]
by orthogonality and Cauchy's inequality. Convexity bounds
the integral by $p^{2s}$ times the maximum with $f$
restricted to a single residue $c\bmod p$. Translate
by $-c$. The power sums of order $j$ on the two separated
tuples agree modulo $p^j$. The first tuple costs $U^d$.
To specify the other power sums modulo $p^d$ costs at
most $p^{D_0-d}$. There are at most $d!$ preimages by
Newton's identities modulo $p$, followed by unique lifting
with the nonsingular Vandermonde Jacobian, since $p^d>U$.
The remaining variables after division by $p$ cost at most
$J_{s,d}(\lceil U/p\rceil)$, even for prescribed differences
of the sums, by orthogonality and the triangle inequality.

Sum over positions and primes, square and cancel the common
factor $J_{s+d,d}(U)$. The exponent from the integral is
\[
  2s-D_0+\Delta+d+(d^2-\Delta)/d
                   =2(s+d)-D_0+(1-1/d)\Delta .
\]
The cost in the logarithm of the constant per step is
$O(d^5+s\log(2d))$, including the choices and rounding.
For $U\le\exp(10d^4)$ a logarithmic cost $O(d^6)$ covers
the trivial bound. Iterating $\lceil d\log(10^5d^2)\rceil$
times proves \eqref{eq:moment}.

If $Q$ is a real polynomial of degree $k\ge3$ with leading
coefficient $\alpha_0$ and
$U^{1/100}\le M=|\alpha_0|U^k\le U^{1/5}$, it follows that
\begin{equation}\label{eq:weyl}
      \abs{\sum_{n\le U}e(Q(n))}
           \ll \exp(O(k^{10}))U^{1-c/k^3}
\end{equation}
for an absolute $c>0$. Take $d=k-1$ and $s$ as in
\eqref{eq:moment}. Translation by an integer
$j\le U/\sqrt M$ changes the sum by $O(U/\sqrt M)$ and
the degree-$d$ coefficient by $k\alpha_0 j$, leaving
the leading coefficient fixed. With step $\lceil U/(kM)\rceil$
there are $\gg\sqrt M$ translates with degree-$d$
coefficients separated modulo one by $\ge U^{-d}$
for $U>\exp(10k^4)$, since their total variation is
below $1/2$. In the $s$th power group by the sums of powers
of orders below $d$, at most $(2s)^{d-1}U^{D_0-d}$
possibilities. Cauchy's inequality over these groups and
the additive large sieve \cite{MV} in the last power sum
of length $\le sU^d$ bound the sum of the $2s$th powers
over translates by
$(C_0s)^d U^{D_0}J_{s,d}(U)$. Indeed the degree-$k$
phases are fixed coefficients, and summing their squared
grouped moduli costs at most this count of equal power
sums through order $d$. Divide by the number of translates
and use \eqref{eq:moment}. Taking $2s$th roots gives
\eqref{eq:weyl}, enlarging the constant for smaller $U$.

\subsect{Cancellation on a horizontal line}
Suppose $h\ne0$. For $N\ge W_*$, $N<N'\le2N$,
$|t|\le6 L^H$, and also allowing $|h|\le2CX$,
\begin{equation}\label{eq:hecke}
 \sum_{N<N\ra\le N'}\Psi_h(\ra)(N\ra)^{-\mathrm i t}
                         \ll N^{1-c_1/\ell^{C_1}}
\end{equation}
for some positive constants $c_1,C_1$.
Use all the generators in the annulus, divide by four and
split into residue classes modulo $m_1$. Up to a constant
on each class the phase in radians is
$h\ang z-t\log(Nz)$. Put $S=\sqrt N$, $R=\max(|h|,|t|)$.
If $R\le S^{1/4}$, use the vanishing area integral with
error $O_{m_1}((1+R)S)$ by boundary length and gradient.

Otherwise set
\[
 \gamma=\frac{\log R}{\log S},\qquad
 k=\lceil 8\gamma\rceil+1,\qquad
 U=\flr{S^{1-\gamma/(k+1/2)}},\qquad
 \nu=\frac{\gamma}{2k+1}.
\]
Thus $3\le k\ll_{H,C}\ell^{18}$ and $1/36\le\nu\le1/16$.
On a horizontal line of step $m_1$, the coefficient of
order $k$ at $z$ for the phase in turns is, up to sign,
\[
       \frac{m_1^k}{2\pi k}
               \Re\big((-2t-\mathrm i h)z^{-k}\big).
\]
Remove angles within $S^{-1/200}$ of a zero of this
sinusoidal factor, at cost $O(k(S^{2-1/200}+S))$ lattice
points. On the remaining intervals its coefficient obeys
\[
          R S^{-k-1/200-o(1)}\le|\alpha_0|
                                     \le R S^{-k+o(1)} .
\]
Factors exponential in $k$ are $S^{o(1)}$ uniformly.
There are $O(k)$ intervals per line. Use full blocks of
$U$ points, dropping $O_{m_1}(k SU)$ boundary points.
On each block the logarithm series bounds the remainder
at degree $k$ by
$O(R(C_2 m_1U/S)^{k+1})=S^{-\nu+o(1)}$, while
\[
              S^{\nu-1/200-o(1)}
                  \le|\alpha_0| U^k\le S^{\nu+o(1)}.
\]
These bounds are between $U^{1/100}$ and $U^{1/5}$.
Apply \eqref{eq:weyl} on each block. Since $\log S$
dominates every fixed power of $\ell$, its saving absorbs
the exponential constant, proving \eqref{eq:hecke}.

\subsect{A local disk argument}
For $h\ne0$, $\Re s\ge1-r_*$ and $|\Im s|\le6 L^H$,
\[
                    |L(s,\Psi)|+|L(s,\Psi^2)|\ll\log W_* .
\]
Count ideals up to $W_*$, then sum \eqref{eq:hecke}
dyadically using partial summation for the real power.
This also gives holomorphy on the disks below. The square
has nonzero angular type as well.

For $h=0$ we have only finitely many fixed characters.
A nonprincipal one has partial sums $O_{m_1}(\sqrt N)$
up to norm $N$ by counting residue classes in a disk.
In the same strip we therefore have a bound $L^{O_H(1)}$
for the two functions, allowing also the factor
$1+|s-1|^{-1}$ for a principal square. For this last
bound use the area main term in the same disk count.
A real nonprincipal character of type zero has
$L(1,\Psi)\ne0$. To recall the argument, the completed
ideal series is obtained by Mellin integration of the
Gaussian theta sum over nonzero generators with the
periodic character, divided by four. Poisson summation in
each residue class shows that at zero the theta sum has
only a possible area term of order $1/t$ and a constant
from the origin, up to $O(t^{-1}\exp(-c/t))$. The area
term vanishes for a nonprincipal character. Thus in
$\Re s>0$ the product of $L(s,\Psi)$ with the principal
series of the same modulus has only a possible pole at
one. Its coefficients on ideals are nonnegative and are
at least one on squares prime to the modulus, by the local
geometric series. If the pole cancelled, Taylor expansion
at $s=2$ would give convergence at $s=1/2$ by positivity
and termwise summation, contradicting divergence on these
squares.

Suppose $\beta+\mathrm i t$ violates \eqref{eq:zerofree}.
For a principal square we may assume $|t|$ bounded below
by a fixed positive constant by the preceding nonvanishing
and finiteness. Set $s_0=1+\delta+\mathrm i t$. On the
disk of radius $r_*/2$ about this point the function is
holomorphic with modulus $L^{O(1)}$, and the central
modulus is $\gg\delta$ by the Euler product. We have
\[
 -\Re\frac{L'}{L}(s_0,\Psi)
    \le-\sum_{|\rho-s_0|\le r_*/4}\Re\frac1{s_0-\rho}
                            +O(\ell/r_*)
\]
with zeros counted with multiplicity. Indeed Jensen's
formula counts $O(\ell)$ such zeros. Divide out their
Blaschke factors in the larger disk. This preserves the
boundary modulus and does not decrease the central value
in modulus. The quotient has a logarithm on the smaller
disk with central derivative $O(\ell/r_*)$ by
Borel--Carath\'eodory. The denominators of the Blaschke
factors cost $O(1/r_*)$ each.

All real parts in the sum are nonnegative. Keep the
violating zero and apply the same bound dropping all
zeros at $1+\delta+2\mathrm i t$ for $\Psi^2$.
Positivity of $3+4\cos x+\cos(2x)$ at prime ideal powers
and the simple pole of the Gaussian zeta function imply
\[
             0\le 3/\delta-4/(1.1\delta)+O(1+\ell/r_*),
\]
which is impossible since $\delta\ell/r_*=1/\ell$.
This proves \eqref{eq:zerofree}.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
research, writing, bibliography and internal reviews.
These are proposed proofs. No part is claimed to have been
verified and understood by a human. The supplementary file
\texttt{Strata.lean} checks selected algebraic identities for
the exchanges and a finite variance estimate given pairwise
bounds, using Lean 4.35.0 and Mathlib at \texttt{56a005855ea1}.
The supplementary Python script checks finite examples by
exact enumeration. The analytic estimates and the main
theorems have not been formally verified.


\begingroup
\small
\begin{thebibliography}{99}
\raggedright
\interlinepenalty=10000
\setlength{\itemsep}{1.05pt}

\bibitem{Questions}
F.~Alderliefste (coord.), \emph{Forgotten open questions
from classical works of mathematics, the Nine Chapters to
Ernst Steinitz}, 2026. Written by Claude Opus 5.5, Claude
Opus 5.6 and Gemini 4 Neon.
\href{https://hexagonmath.org/pdf/2612.07480v1}{Hexagon 2612.07480},
Problem~10, pp.~21--22.
\href{https://github.com/KokunoYumeto/forgotten-open-questions}{Source files}.

\bibitem{BFMW}
J.~W.~Bober, D.~Fretwell, G.~Martin and T.~D.~Wooley,
\emph{Smooth values of polynomials}, J. Aust. Math. Soc.
\textbf{108} (2020), 245--261. \doi{10.1017/S1446788718000320}.
Cited version \arp{1710.01970v1}.

\bibitem{Coleman}
M.~D.~Coleman, \emph{A zero-free region for the Hecke $L$-functions},
Mathematika \textbf{37} (1990), 287--304.
\doi{10.1112/S0025579300013000}.

\bibitem{Dartyge}
C.~Dartyge, \emph{Entiers de la forme $n^2+1$ sans grand
facteur premier}, Acta Math. Hungar. \textbf{72} (1996),
1--34. \doi{10.1007/BF00053694}.

\bibitem{DG}
D.~Del Gobbo, \emph{Positive M\"obius values of $n^2+1$.
An elementary three-norm construction with small prime factors},
version 0.1, 2026. \doi{10.5281/zenodo.24575161}.

\bibitem{Ford}
K.~Ford, \emph{The distribution of integers with a divisor in
a given interval}, Ann. of Math. (2) \textbf{168} (2008), 367--433.
\doi{10.4007/annals.2008.168.367}. Cited version \arp{math/0401223v5}.

\bibitem{FordInt}
K.~Ford, \emph{Vinogradov's integral and bounds for the Riemann
zeta function}, Proc. London Math. Soc. (3) \textbf{85}
(2002), 565--633. \doi{10.1112/S0024611502013655}.
Cited version \arp{1910.08209v1}.

\bibitem{FGK}
K.~Ford, B.~Green and D.~Koukoulopoulos, \emph{Equal sums in random
sets and the concentration of divisors}, Invent. Math. \textbf{232}
(2023), 1027--1160. \doi{10.1007/s00222-022-01177-y}. Cited version
\arp{1908.00378v3}.

\bibitem{FQ}
K.~Ford and G.~Qian, \emph{The distribution of divisors of polynomials},
Mathematika \textbf{66} (2020), 395--415.
\doi{10.1112/mtk.12033}. Cited version \arp{1910.02832v2}.

\bibitem{Harman08}
G.~Harman, \emph{On values of $n^2+1$ free of large prime
factors}, Arch. Math. (Basel) \textbf{90} (2008), 239--245.
\doi{10.1007/s00013-007-2404-z}.

\bibitem{Harman}
G.~Harman, \emph{Two problems on the greatest prime factor
of $n^2+1$}, Acta Arith. \textbf{213} (2024), 273--287.
\doi{10.4064/aa230710-18-12}.

\bibitem{HZ}
J.~Hou and H.~Zhao, \emph{Equal subset sums and close divisors}, 2026.
\arp{2609.26014v1}.

\bibitem{JT}
O.~J\"arviniemi and J.~Ter\"av\"ainen,
\emph{Gaussian almost primes in almost all narrow sectors},
Rev. Mat. Iberoam. \textbf{40} (2024), 1293--1350.
\doi{10.4171/RMI/1452}. Cited version \arp{2303.05822v2}.

\bibitem{KOP}
T.~Khale, C.~O'Kuhn, A.~Panidapu, A.~Sun and S.~Zhang,
\emph{A Bombieri--Vinogradov theorem for primes in short intervals
and small sectors}, J. Number Theory \textbf{229} (2021), 142--167.
\doi{10.1016/j.jnt.2021.04.004}. Cited version \arp{2008.09677v3}.

\bibitem{KTHooley}
D.~Koukoulopoulos and T.~Tao,
\emph{An upper bound on the mean value of the Erd\H os--Hooley
Delta function}, Proc. London Math. Soc. (3)
\textbf{127} (2023), 1865--1885. \doi{10.1112/plms.12572}.
Cited version \arp{2306.08615v4}.

\bibitem{MaoSong}
Y.~Mao and Y.~Song, \emph{Close divisors of typical integers: The
Ford--Green--Koukoulopoulos conjecture}, 2026. \arp{2609.22296v2}.

\bibitem{MR}
K.~Matom\"aki and M.~Radziwi\l\l,
\emph{Multiplicative functions in short intervals},
Ann. of Math. (2) \textbf{183} (2016), 1015--1056.
\doi{10.4007/annals.2016.183.3.6}. Cited version \arp{1501.04585v4}.

\bibitem{Maynard}
J.~Maynard, \emph{Primes in arithmetic progressions to large
moduli III: Uniform residue classes}, Mem. Amer. Math. Soc.
\textbf{306} (2025), no. 1544. \doi{10.1090/memo/1544}.
Cited version \arp{2006.08250v1}.

\bibitem{MV}
H.~L.~Montgomery and R.~C.~Vaughan,
\emph{The large sieve}, Mathematika \textbf{20} (1973), 119--134.
\doi{10.1112/S0025579300004708}.

\bibitem{Najman}
F.~Najman, \emph{Smooth values of some quadratic polynomials},
Glas. Mat. Ser. III \textbf{45} (2010), 347--355.
Cited version \arp{1005.1535v1}.

\bibitem{Farey}
B.~Pouly, \emph{Both Liouville signs on monic quadratic
polynomials}, 2026. \doi{10.5281/zenodo.25442297}.

\bibitem{Quad}
B.~Pouly, \emph{Liouville signs and divisors in intervals
for quadratic values}, 2026. \doi{10.5281/zenodo.25447186}.

\bibitem{Roots}
B.~Pouly, \emph{Liouville cancellation on quadratic values
selected by their divisors}, preprint, 2026.
\doi{10.5281/zenodo.25455961}.

\bibitem{Ends}
B.~Pouly, \emph{Liouville signs in factorizations of quadratic
values}, preprint, 2026. \doi{10.5281/zenodo.25581880}.

\bibitem{Stormer}
C.~St{\o}rmer, \emph{Quelques th\'eor\`emes sur l'\'equation
de Pell $x^2-Dy^2=\pm1$ et leurs applications},
Skrifter, Videnskabs-Selskabet i Christiania, I.
Math.-Naturv. Kl. (1897), no.~2.

\end{thebibliography}
\endgroup
\end{document}